\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,hmargin=1.08in,top=1in,bottom=1.05in,footskip=30pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{hyperref}
\hypersetup{
  hidelinks,bookmarksnumbered=true,
  pdftitle={Equivalence of Weighted Pushdown Automata with Bounded Height Reversals},
  pdfauthor={Qian Peng and Peiwei Wu},
  pdfsubject={Uniform decidability for finite reversal bounds and zero testing for word series},
  pdfkeywords={weighted pushdown automata, equivalence, formal power series, height reversals}
}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\newtheorem*{wordlemma}{Word-column lemma}
\newcommand{\beprop}{\textup{(BE)}}
\newcommand{\bbF}{\mathbb F}
\makeatletter
\renewcommand{\@maketitle}{%
  \begingroup\centering
  {\LARGE\bfseries\@title\par}
  \vskip 1.05em
  {\large\begin{tabular}[t]{c}\@author\end{tabular}\par}
  \vskip .6em
  {\normalsize\@date\par}
  \endgroup
  \vskip .55em}
\makeatother
\title{Equivalence of Weighted Pushdown Automata\\with Bounded Height Reversals}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{\texttt{qianpeng@student.unimelb.edu.au}}.} \and Peiwei Wu}
\date{2026-12-31}

\begin{document}
\maketitle
\begin{abstract}
We give a single algorithm for deciding equivalence of one-way weighted
pushdown automata over any effective commutative field, in every
characteristic. The input includes a finite bound on stack-height
reversals. Silent moves are allowed, with finitely many successful runs
per word before cancellation. A first-return decomposition groups
balanced paths by their number of peaks. Each peak count gives a
linear system whose forcing terms include products of lower-level
series. The input does not mark the cuts between factors, so
contributions from different cuts can cancel. We prove a zero test
for the hierarchy obtained by alternating linear grammar systems with
closure under sums, products and inversion at a nonzero constant term.
Independent variables in the gaps of a word recover lower-level
presentations from division-ring identities. Once dependencies in a fixed
zero relation have been eliminated, the leading coordinates reached by
prefixes of length at most \(n\) span a space of dimension \(O(n+1)\),
even when an inverse allows repeated returns to a factor. This bound
yields finite certificates of derivative identities checkable one
level lower. Searching concurrently for a certificate and a
distinguishing word decides equivalence without an explicit complexity bound.
\end{abstract}

\section{Introduction}\label{sec:intro}

On input \(ab\), one run may empty the stack after \(a\) and another
after \(b\). If the first excursion has series \(a+ab\)
and the remaining path has series \(b-1\), the product is
\[
             (a+ab)(b-1) = ab-a+abb-ab = abb-a .
\]
The cuts \(a\mid b\) and \(ab\mid e\) contribute \(1\) and \(-1\)
to the same coefficient, which vanishes even in characteristic two.
Here \(e\) is the empty word and \(1\) its series.

An unmarked product can satisfy a short linear equation even when
both factors have infinite residual rank. Over \(a,b\) let
\[
       W=b,\qquad D=-W(1-W)^{-1},\qquad
       P=1+aPW,\qquad Q=1+DQa .
\]
Removing \(a^n\) from the left of \(P\) or the right of \(Q\) gives
\(PW^n\) or \(D^nQ\), respectively. Each family is independent since
its \(n\)th member has least nonzero length \(n\). Yet \(WD=W+D\)
gives a linear equation for the product,
\[
                  PQ=aPQ+PQa+P-aP+Q-Qa-1 .
\]
Indeed \((P-1)(Q-1)=aP(W+D)Qa\). Here at most one cut contributes.
The nonempty words \(a^n b^n\) of \(P\) form a prefix code.
Each starts with \(a\), whereas every nonempty word of \(Q\)
starts with \(b\). Hence the empty prefix cannot compete with a
nonempty one.

\subsection{The decision problems}

Both machines use the same finite alphabet and field, with effective
arithmetic, equality and inversion of nonzero elements. They start
with empty stacks. A move reads one letter or is silent, and either
kind can change height. Deleting zero increments leaves a sequence of
signs. A sign change is a reversal, and a change from positive to
negative is a peak. A successful run reads the whole word and makes
a final choice, possibly with a nonempty stack. Its weight is the
product of its initial, transition and final weights. Equivalence is
equality of the sums of these weights on every word.

A guard excludes runs that exceed the bound. Under the alternative
promise every successful run respects it. In either case each word, including
\(e\), must have only finitely many successful runs before cancellation.
Even a choice of weight zero counts.
Section~\ref{sec:machines} gives the transition rules and reduction.

\begin{theorem}[Pushdown equivalence]\label{thm:main}
There is an algorithm that takes a nonnegative integer \(k\) and two
one-way weighted pushdown automata with at most \(k\) height reversals
and decides equivalence. It works over every effective commutative
field, in any characteristic, with silent transitions and finite
success as above. The bound can be enforced in finite control or
promised on the successful runs.
\end{theorem}

A presentation over the common alphabet \(\Sigma\) specifies a word
series recursively. Over a field \(K\) let
\(S=K\langle\!\langle\Sigma\rangle\!\rangle\) be the ring of word
series, with product \((fg)(w)=\sum_{uv=w}f(u)g(v)\), including
both end cuts. Write \(R\) for the recognizable, or regular, series.
Let \(E_0=R\). For \(i\ge1\), we form \(H_i\) from the entries
of simultaneous finite systems
\[
               X_j=F_j+\sum_{u,\ell,v} c_{ju\ell v}\,uX_\ell v,
   \qquad F_j\in E_{i-1},\quad c_{ju\ell v}\in K,\quad |uv|>0.
\]
The sums are finite and presentations of the \(F_j\) are given.
We allow sums and regular multipliers on either side in \(H_i\).
Induction on word length gives uniqueness. If terms with \(u=v=e\)
occur, we first collect them and solve the resulting constant
system, which must be invertible.
Let \(E_i\) be the closure of \(H_i\) under sums, products and inverses
of series with nonzero empty coefficient. This includes matrix inversion
at an invertible constant matrix, by normalizing that matrix to the
identity and eliminating with unit pivots. We have
\(E_{i-1}\subseteq H_i\subseteq E_i\).

The input below is a presentation. No test for membership in a level
is needed. The second assertion turns separate finite-span conditions
on repeated blocks into joint finite span in the presence of errors
from a fixed finite-dimensional space.

\begin{theorem}[Zero testing]\label{thm:series}
Given \(i\ge 0\) and an \(E_i\)-presentation over an effective
commutative field, one can decide whether the series is zero.
Over the auxiliary field of Section~\ref{sec:basic}, each \(E_i\)
also has the bounded-error property of Section~\ref{sec:errors}.
\end{theorem}

A machine needs at most \(p=\lceil k/2\rceil\) levels.
For example, the sign sequence \(++-+--\) has two peaks inside one
excursion. When the outermost push and pop are removed, the two inner
excursions contribute a product. In general the splits at level \(i\)
use two strictly smaller positive peak counts. The sum of their products belongs to
\(E_{i-1}\), so a single linear system handles the enclosing pairs.

\subsection{Context and proof strategy}\label{sec:context}

Ginsburg and Spanier~\cite{gs} characterized the languages of finite-turn
pushdown automata as the ultralinear languages. Valiant~\cite{valiant}
decided equivalence for deterministic finite-turn machines, and
S\'enizergues~\cite[Theorem~87]{sen} did so for deterministic pushdown
automata without a turn bound. Both results concern languages.
Forejt et al.~\cite{forejt} study rational transition probabilities
and acceptance by empty stack. In the visibly pushdown subclass,
a common partition into calls, returns and internal letters
determines the stack action. Here runs on one word can have different
height histories and contribute different weights. For unambiguous
machines with unit weights the sum is the language indicator, so
Theorem~\ref{thm:main} also decides equivalence in that setting.

Ibarra and McQuillan~\cite{im} characterize finite-turn languages
by paired \(2m\)-tape nondeterministic finite automata and a
well-formed pattern for assembling their tapes. Already for one
turn, \((x,y)\mapsto x\bar y\),
where the bar reverses a word, sends both \((a,b)\) and \((ab,e)\)
to \(ab\). We must sum weights over the whole fiber, including silent
choices. Equality on tuples would be too strong. A marked middle
keeps the two parts separate, as in the multitape reduction of Balaji
et al.~\cite{balaji} for linear grammars.
Harju and Karhum\"aki~\cite{hk}
decide multiplicity equivalence on tuples.

For field weights, Peng and Wu~\cite[Section~10]{multicounter} give
an explicit singly exponential witness bound for linear grammars and
unmarked one-turn pushdown automata with finite success, allowing silent
moves. Their result for multiple reversals concerns counters.
For one counter with finite success, equivalence with binary rational
weights is in \(\mathsf{PSPACE}\) even without a reversal
bound~\cite[Section~6]{onecounter}.
A counter records the height alone. A stack also records the ordered
word of symbols that later pops must match.

Salomaa and Soittola~\cite{ss} develop the theory of rational word
series. Kuich~\cite{kuich} studies multiplicity equivalence for
context-free grammars. Honkala~\cite{honkala97} decides equivalence
for algebraic series over a computable field with supports in
a given bounded expression \(w_1^*\cdots w_m^*\).
For a quasiregular seed \(r\) of this kind (\(r(e)=0\)) with
coefficients in a fixed positive subsemiring of the field,
Honkala~\cite{honkala} also allows
iteration of the positive closure \(r^+=\sum_{j\ge1}r^j\).
The resulting support can be unbounded. The nonempty
even binary palindromes escape both restrictions. There are \(2^n\)
of length \(2n\), whereas a bounded expression has polynomial growth.
Positivity gives \(\operatorname{supp}(r^+)=(\operatorname{supp}r)^+\),
which is closed under concatenation. Yet \(aa\) and \(bb\) are palindromes
and \(aabb\) is not. Clemente~\cite[Theorem~3]{clemente} decides
equivalence of finite-variable polynomial \(P\)-automata over
the rationals on finite alphabets for bilinear, associative,
commutative \(P\)-products.
Here the scalars commute, but concatenation gives \(ab\ne ba\).

For at most four reversals we reduce equivalence to finitely many zero
tests, each on a linear series plus a sum of products of two linear
series. An outer pair of stack operations may enclose both factors.
We remove that enclosing linear system by shortest-suffix elimination.
The unambiguous linear grammar test in~\cite{cfg} uses this operation
for two unambiguous starts and rules \(A\to u\),
\(A\to aBv\) and \(A\to Bv\), with \(a\) a letter, \(u,v\) terminal
words and \(v\ne e\) in the last form. Here the forcing may itself
be a product, and the equations used in elimination have lower series
as coefficients.

Two obstacles arise when this method is iterated. First, even a
one-peak series can have exponentially many independent residuals.
For \(S_1=\sum_{x\in\{a,b\}^*}x\bar x\), the matrix
\((S_1(u\bar v))_{|u|=|v|=n}\) is the identity.
Multiplying by \(\sum_{j\ge0}c^jd^j\) on fresh letters preserves
this matrix on the tests \(u\bar v c^jd^j\) for \(j>0\).
Consequently we must control cancellations involving a whole family
of lower-level terms. Sections~\ref{sec:mixed}--\ref{sec:families}
do so by marking a position and varying the weighting of the suffix.
An intersection argument with one parameter in each gap recovers
ordinary lower-level presentations from fractions.

Second, inversion allows a derivative to return to the same factor
arbitrarily often. Sections~\ref{sec:restart}--\ref{sec:cancel}
bound the space of leading coefficients in a zero relation and show
how to cancel these returns for finitely many subsequent steps.
Using the structure theorem of Small and Warfield~\cite{sw}, we
obtain a finite list of polynomials whose powers detect infinite
growth (Section~\ref{sec:module}). A certificate in
Section~\ref{sec:cert} describes finitely many families of derivatives.
The lower zero test checks their empty outputs and the identities
that keep their span closed under each letter. Meanwhile a search
through words detects inequality. Neither search uses division rings.

\section{Linear systems and weighted quotients}\label{sec:basic}

We need an enumerable field for the search and fresh centers for
matrix evaluations. Let \(K\) be the field generated by the input
constants over the prime field, with countably many independent
transcendentals adjoined. We enumerate expressions starting from the
input constants, \(0,1\) and the parameters, testing equality and
rejecting divisions by zero. We need neither an enumeration of the
input field nor an algorithm for its characteristic. The embedding
reflects coefficient equality. Each finite construction uses only
finitely many parameters, also over rational function extensions of
\(K\). For an empty alphabet the only coefficient to test is at \(e\).

Put \(D_v f(w)=f(vw)\) and \(R_v f(w)=f(wv)\). Thus
\(D_a D_v=D_{va}\), \(R_a R_v=R_{av}\), and
\[
       D_a(fg)=(D_a f)g+f(e)D_a g,\qquad
       R_a(fg)=f(R_a g)+(R_a f)g(e).
\]
An index that is a free polynomial in \(K\langle\Sigma\rangle\)
always denotes linear extension in the word index. In particular
updates acting on the left satisfy
\(A[a_1\cdots a_\ell]=A_{a_\ell}\cdots A_{a_1}\), \(A[e]=I\)
and \(A[uv]=A[v]A[u]\). The bar reverses each monomial linearly
and fixes the constant term. Transposing arrays and reversing their word
entries exchanges left and right updates. Dimensions and spans are
over \(K\) unless otherwise indicated. An array belongs to a class
when all its entries do. A series or matrix is \emph{proper} if its
empty coefficient is zero.

Fix an induction step and abbreviate
\[
                      E=E_{i-1},\qquad H=H_i,\qquad G=E_i .
\]
We call members of \(E\) lower series at this step.

\subsection{Coordinates for a linear layer}\label{sec:coordinates}

A regular series has a finite representation \(f(w)=l M_w\rho\),
where the letter matrices multiply in reading order,
\(M_{uv}=M_u M_v\). Closing \(l\) under right multiplication by them
computes the reachable row span. Testing \(\rho\) against a basis
decides zero. The usual path constructions give sums, products and
quotients. For a unit inverse, normalization of the empty coefficient
reduces inversion to iteration of a proper series. In particular
\(D_a f^{-1}=-f(e)^{-1}(D_a f)f^{-1}\).

A finite list in \(H\) can be included in a joint row \(h\) with
specified \(h(e)\) and
\begin{equation}\label{eq:affine}
                   D_a h=h A_a+b_a,\qquad A_a\in R,\quad b_a\in E .
\end{equation}
To make left derivatives close we first have to sum the rules
with empty left context. Splitting nonempty left contexts into
letters gives \(h=b+hJ+\sum_a a h T_a\), where \(J\) is proper
and regular after normalization. Right multiplication by
\((I-J)^{-1}\) followed by a left quotient gives \eqref{eq:affine}.
Regular multipliers
are realized by adjoining finite paths on the appropriate side.
Conversely, prefixing the equations in \eqref{eq:affine} by their
letters and summing reconstructs the layer. A right multiplier can
be spelled by finite states starting from its right end. The
reflected column presentation uses \(R_a\).

These formulas prove by induction that \(E,H,G\) are stable under
fixed left and right quotients and reversal. We shall also use a
finiteness consequence. Every finite subset of \(G\) lies in a finitely
generated \(K\)-subalgebra of \(G\) stable under all \(D_a\).
Generators are the linear coordinates, finite residual bases for
the regular coefficients, the recursive lower lists and the inverses
in the expressions. The product and inverse rules show
that all generator derivatives belong to this algebra. The same holds
in \(E\) and, separately, for right quotients.

\subsection{Matrix evaluations and probes}\label{sec:probes}

At a fixed size the entries of an ordinary series on letter matrices
near zero are rational functions. Each layer gives a finite scalar
linear system on the entries, followed by rational operations.
The evaluations respect block sums. They are
regular at tuples with simultaneously strictly upper triangular
constant matrices. In a sufficiently long product of layer operators,
the constant letters accumulate on one side or the other until the
product is zero. For a unit inverse the diagonal blocks are invertible
by the empty-value condition. This also proves validity of formal
expansions at such tuples.

For constant matrices \(N_a\) of size \(m\), a fresh central \(t\)
and free letters \(x_a\), substitution of \(tN_a+x_a I_m\) preserves
each presentation class over the enlarged field. After expansion
the terms without free letters can be solved out since the new
constant system is invertible at \(t=0\). The ordinary inverses
have invertible empty blocks over \(K(t)\). Each fixed Taylor
coefficient at \(t=0\) belongs to the original class. Equating powers
uses a finite triangular enlargement of a linear layer, and for an
inverse one uses the coefficient recursion of the inverse identity.

A \emph{probe} is a tuple \(M_a(s)\) over \(K(s)\), regular at zero,
with simultaneously strictly upper triangular constant matrices. Put
\[
                  r_f=\sum_v f(v)M_v,\qquad
                  V_f=\sum_v M_v R_v f .
\]
Only finitely many words contribute at each order in \(s\). With
initial and final vectors these probes realize the word weights of
\(\sum_{j\ge0}s^j pQ^j r\) and their reversals, for words \(p,r\)
and any free polynomial \(Q\). For \(c=Q(e)\), empty repetitions
before the first nonempty monomial contribute \((1-sc)^{-1}\).
A loop for each nonempty monomial carries its coefficient times
\(s/(1-sc)\), accounting for the empty repetitions after it.
After adjoining the fixed paths and contracting empty edges,
every loop spends a positive power of \(s\). The constant edges
therefore admit an acyclic ordering, also for scalar \(Q\).

\paragraph{A linear bound for continuation tests.}
For fixed \(f\in G,p,Q\), the rational functions
\begin{equation}\label{eq:cost}
                   \sum_{j\ge0}s^j f(pQ^j w),\qquad |w|\le n,
\end{equation}
span a space of dimension \(O(n+1)\) over \(K\). The first letter
of a nonempty continuation \(w\) marks a unique bridge. We use block
upper triangular letters with the prefix probe and the free letters
on the two diagonals and a rectangular unit on the bridging letter.
In the off-diagonal block the coefficient of the rest of \(w\)
sums precisely the required prefixes. We combine the units with the entries
of the final vector and contract with the initial vector.

For a linear layer, the unknown off-diagonal entries satisfy linear
equations with scalar matrices on the left and free word contexts on
the right. Flattening the scalar indices gives a regular matrix inverse
over \(K(s)\), with invertible constant system at \(s=0\).
The inhomogeneous terms use the lower blocks and the two diagonal
evaluations. A product has its bridge in one factor. For an inverse
the bridge is minus the left diagonal inverse times the operand
bridge times the right diagonal inverse. Thus the resulting series
uses sums and products of fixed ordinary series over \(K\), scalar
functions of \(s\) and regular series over \(K(s)\). Through length
\(n\) each regular path uses \(O(n+1)\) factors from a fixed list
of scalar functions. A common denominator to a power \(O(n+1)\)
leaves numerator degrees \(O(n+1)\). There is just one parameter
\(s\), and the empty continuation adds at most one dimension per
entry. The bound follows also for finite lists. The same calculation
shows that weighting a prefix or suffix by a probe preserves \(E_j\)
over \(K(s)\), as made explicit in Section~\ref{sec:weighted}.

\subsection{Bounded errors and elimination}\label{sec:errors}

An error is called bounded here when it ranges over a fixed
finite-dimensional space. No bound on its scalar coefficients is
intended. A class has property \beprop{} if the following implication
holds, also after reflection and for finite arrays. Suppose
\begin{equation}\label{eq:be}
                         f_{va}=D_a f_v+d_{v,a}
\end{equation}
with \(f_e\) and a finite spanning list for the errors in the class.
If \(\{f_{vQ^j}:j\ge0\}\) has finite span separately for each word
\(v\) and free polynomial \(Q\), then all the \(f_v\) together have
finite span. The separate bounds may depend on \(v,Q\). Regular
series have this property by their finite quotient spaces.

The following linear statement is proved in Appendix~\ref{app:word}.
\begin{wordlemma}
Let \(c_{va}=A_a c_v+d_{v,a}\) be a column recursion over \(S\) with
bounded errors. Suppose the matrix entries, the initial column and an
error basis have rational evaluations at \(s\) times every tuple of
constant square matrices of every size. If the \(c_{vQ^j}\) have
finite span separately for every \(v,Q\), all \(c_v\) have finite span.
\end{wordlemma}

A row in \eqref{eq:affine} may be made right independent over \(R\)
modulo \(E\). This means \(hC\in E\) implies \(C=0\) for columns
over \(R\). In a dependence let \(v\) be shortest with
\(C(v)\ne0\). Then \(R_v(hC)=h R_v C\), since all shorter suffixes
give zero columns. A unit entry of \(R_v C\) expresses the corresponding
coordinate of \(h\) in terms of the others. Each substitution removes
one coordinate. Independence over \(E\) modulo \(E\) is possible
by the same argument if we allow \(A_a\) in \(E\).
Both choices have reflected forms. These reductions first serve as
existence statements.

Assume \beprop{} for \(E\). Then \(H\) has \beprop{}. In joint
independent regular coordinates modulo \(E\) for the initial value
and errors of \eqref{eq:be}, write \(f_v=hC_v+L_v\).
The columns satisfy the word-column lemma with \(A_a\) regular, since
the block hypothesis passes to them by independence. Once they have
finite span, the errors in the recursion for \(L_v\) are bounded by
the product rule. The block hypothesis now passes to \(L_v\), and
\beprop{} for \(E\) applies. We will also need
\begin{equation}\label{eq:detect}
 \left.
 \begin{array}{l}
 f\in H,\ \text{and for each }v,Q\text{ the family}\\
 \{R_{\overline{vQ^j}}f:j\ge0\}\text{ has finite span modulo } E
 \end{array}\right\}
 \quad\Longrightarrow\quad f\in E .
\end{equation}
In reflected regular coordinates the word-column lemma gives
finite span of the entire right orbit modulo \(E\). For lifts of a
basis, each right letter quotient is a scalar combination of the
lifts plus one of finitely many lower errors. The resulting scalar
system expresses the lifts as sums of constants and errors with
regular right multipliers. Thus the lifts belong to \(E\).

\paragraph{Effective affine tests.}
Given the lower zero test, \(A_a,b_a\) over \(E\) and \(h(e)\),
we can decide finitely many conditions \(g+hC=0\) with \(g,C\)
over \(E\). We first test \(C\) entrywise. If it vanishes, only
\(g\) remains. Otherwise a search by length finds a shortest suffix
exposing a unit. Its quotient \(g'+hQ=0\) is necessary but may be
weaker, so the original tests remain. Solving at the unit expresses
one coordinate in terms of the others. Substitution gives a smaller
system with reconstructed row \(h'\). We check the omitted empty
value before using \(h(e)\) below. The omitted derivative equation
still needs justification, so for each letter we add the test
\[
             D_a g'+h(e)D_aQ+(h'A_a+b_a)Q=0 .
\]
The derivative of the solved relation minus this equation is the
discrepancy in the omitted derivative equation times the unit entry
of \(Q\). All retained derivative equations hold. Thus the omitted
one follows, and conversely a true solution passes all these tests.
Uniqueness follows by induction on word length. Each elimination
removes a coordinate and uses only lower operations. This provides
an effective check on proposed coordinate substitutions.

\section{Marked positions in fractions}\label{sec:mixed}

In a zero relation we will have to solve for multipliers between
different families of series. The pivots need not have invertible
empty coefficients. We therefore work temporarily in a division
ring \(D\) generated by \(G\). Write \(B\) for its division subring
generated by \(E\), and \(D_0\) for the one generated by \(K\) and
the letters. To recover an ordinary lower presentation after a
fraction calculation, we need \(G\cap B=E\)
(Lemma~\ref{lem:intersection}).

\subsection{The division ring of evaluations}\label{sec:division}

We consider scalar expressions in grammar series and rational
operations defined at some positive generic matrix size. At each
size their entries are rational functions of independent commuting
letter entries. Direct sums preserve definedness and any witness of
inequality. At a common multiple of finitely many witnessing sizes
the corresponding nonempty open sets intersect. We identify expressions
agreeing at every common generic size. Agreement on multiples of one
such size therefore suffices.
For ordinary series this is word equality, by expansion at zero and
strictly triangular word paths.

To invert a nonzero scalar expression we use a cyclic shift.
At a witnessing size \(d\) let \(x_{a,i,j}\) be independent,
\(0\le i,j<d\), with automorphism shifting \(i\) cyclically.
In the skew Laurent division ring over their commutative rational
function field \(F\), impose \(T u=\sigma(u)T\) for \(u\in F\),
where \(\sigma\) is that shift. A nonzero series in \(F((T;\sigma))\)
is invertible by removing its leading monomial and summing a geometric
series in positive powers. We represent coefficients by the diagonals
of their successive conjugates and \(T\) by \(z\) times the permutation
matrix with entry one at \((i,i+1\bmod d)\). The first nonzero
power of \(z\) shows that this representation over \(F((z))\)
is faithful. Each letter is represented by
\[
                         a=\sum_{j=0}^{d-1}x_{a,0,j}T^{d+j}.
\]
The matrix entries of the letters are independent variables times
powers of \(z\), so generic scalar coordinate rational functions embed.
Ordinary series converge by positive order and give the matrix solutions
by uniqueness at zero. Every inverse already required by the expression
exists in the skew ring inductively, since its represented operand is
nonsingular. The resulting nonzero skew element is invertible, hence its
matrix is nonsingular. This proves the assertion, including in positive
characteristic. Clearing commutative denominators specializes an
identity wherever the displayed representatives are defined.

For a central parameter \(s\), the fraction rings \(D(s)\) and
\(B(s)\) admit faithful Laurent expansions. Indeed, for nonzero
polynomials \(p,q\), the system \(pu=qv\) with
\(\deg u\le\deg q\), \(\deg v\le\deg p\) has one more unknown
than equations over the division ring on the right. A nonzero
solution gives a common right multiple. Reflection gives a left
multiple. A nonzero polynomial coefficient has a generic matrix
witness, which persists at common multiples of the domain sizes of
the other coefficients. Hence the generic interpretation over
\(K(s)\) is faithful as well. We need only the resulting embedding
of central fractions from a smaller ground field.

The division ring \(D_0\) generated by \(K\) and the letters contains
\(R\), by the finite linear representation formula. All fraction
expressions below have the matrix-evaluation interpretation above.
We do not assume a general identity algorithm for them.

We use linear representations of fractions. For a class \(J\)
containing the scalars and closed under addition and negation, each
element of the division ring it generates has the form
\(\lambda M^{-1}\rho\) with \(M\) a matrix over \(J\) and constant
selectors. An entry \(f\in J\) occurs in the upper right corner
of the inverse of \(\left(\begin{smallmatrix}1&-f\\0&1\end{smallmatrix}\right)\).
Block sums give addition. Products and inverses use, respectively,
\[
 \begin{pmatrix} M_1&-\rho_1\lambda_2\\0&M_2\end{pmatrix},
 \qquad
 \begin{pmatrix} M&\rho\\ \lambda&0\end{pmatrix}.
\]
The upper right block of the first inverse is
\(M_1^{-1}\rho_1\lambda_2 M_2^{-1}\). The lower right entry of the
second inverse is \(-(\lambda M^{-1}\rho)^{-1}\) by the Schur complement. These constructions preserve
invertibility at any point in the original domain. The same constructions
give a representation over \(H\) with \(M(e)\) invertible for \(G\).

\subsection{A separate parameter in each gap}\label{sec:gaps}

A single center parameter can acquire poles of increasing order as a
word passes through more and more factors of an inverse. Assigning each
gap its own parameter lets adjacent factors share a bounded pole.

\begin{lemma}[Intersection]\label{lem:intersection}
An ordinary series \(f\in G\) whose value in \(D\) belongs to \(B\)
has an \(E\)-presentation.
\end{lemma}

\begin{proof}
Write the value as \(\lambda M^{-1}\rho\) over \(E\).
At some positive common size \(m\), infinitude of \(K\) gives
matrices \(N_a\) with \(M(zN)\) invertible over \(K(z)\).
To keep the pole of each diagonal inverse local to one gap,
we evaluate a retained word \(w=a_1\cdots a_l\) on a chain of
\(l+1\) blocks. For letter \(a\) the diagonal at position \(j\)
is \(z_j N_a\), with independent \(z_j\), and the edge into block
\(j\) is \(I_m\) just when \(a_j=a\). The inverse is defined by
its diagonal blocks. At zero gaps the ordinary systems are invertible
by triangularity. Thus the identity specializes at the combined size,
and the first-to-last block of \(f\) at zero gaps is \(f(w)I_m\).

Let \(U(z)=M(zN)^{-1}\), with pole orders at zero bounded by \(b\).
Suppressing the selectors, triangular inversion sums the following
terms over strict subdivisions \(0=j_0<\cdots<j_q=l\),
\begin{equation}\label{eq:path}
U(z_{j_0})(-M_{j_0j_1})U(z_{j_1})\cdots
             (-M_{j_{q-1}j_q})U(z_{j_q}),
\end{equation}
where \(M_{ij}\) is the evaluated off-diagonal block. For \(l=0\)
there is just the diagonal term. Each factor \(U\) occurs at a
different gap. Negative exponents are thus bounded coordinatewise,
so the joint constant term is independent of extraction order.
At a subdivision
vertex the incident off-diagonal blocks contribute nonnegative endpoint
degrees \(\alpha,\beta\) with \(\alpha+\beta\le b\), and the
vertex contributes \(U[-\alpha-\beta]\). A missing incident edge has
degree zero. All strictly interior gaps of a piece have degree zero.
For fixed endpoint degrees the series on a positive-length piece is
a finite matrix-weighted sum of entries of \(M\) with fixed prefix
and suffix quotients, restricted to nonempty words. Indeed positive
endpoint powers insert exactly that many letters weighted by the \(N_a\).
These piece series belong to \(E\). Remembering a degree from \(0\)
to \(b\) and the matrix indices gives a finite path sum with the
displayed vertex coefficients and proper piece entries. Its positive
paths are summed by an inverse at the identity in \(E\). Adding the
length-zero block once and taking a diagonal entry after applying
the selectors gives the required \(E\)-presentation. In particular
no uniform bound on the number of pieces or the pole order after setting
all gaps equal is needed.
\end{proof}

\paragraph{An example of shared degrees.}
Let \(P=1+aPb\), \(X=bP+Pb\) and \(M=a(1-X)a\). In the division
ring \(aM^{-1}a=(1-X)^{-1}\). At \(a=z,b=0\) the vertex factor is
\(z^{-2}\). At an internal vertex one must test the three formal
splits \((2,0),(1,1),(0,2)\), in the order of the right degree of
the incoming piece and the left degree of the outgoing piece.
The first vanishes here. Indeed \(P=\sum_{n\ge0}a^nb^n\), so every
monomial of \(X\) ends in \(b\). The only monomial of \(M\) ending
in \(aa\) is \(aa\) itself. Using both letters for the right degree
leaves no retained letter, and a strict off-diagonal piece must advance.

Both other splits occur. With both rules for each exterior \(a\)
retained, suppose we omit \((1,1)\) only between advancing inverse pieces.
Over the integers the coefficient of \(bb\) falls from \(4\)
to \(0\), and that of \(abbbab\) from \(1\) to \(0\). The latter
distinction survives in characteristic two. Suppressing only \((0,2)\)
changes the coefficient of \(abb\) from \(1\) to \(2\).

\subsection{Observations on the suffix}\label{sec:observe}

A rectangular bridge on letter \(a\) between diagonal tuples
\(x,M(s)\) gives an off-diagonal block linear in the bridge.
Writing \(\partial_a f\) for its array with separate right indices,
we have at an ordinary probe of Section~\ref{sec:basic}
\[
                  \partial_a f(x,M)=\sum_v (R_{av} f)(x)M_v .
\]
The left letters remain free. On a general rational right tuple
\(M(s)\) we define the block by the mixed equations. The displayed
word sum requires an expansion, as at a probe with acyclic constant
edges. In a linear layer, separating the right indices leaves a
system with left word multipliers and scalar right entries. We
require invertibility at left zero of this mixed system, and
invertibility of the right diagonal systems. Unit pivots at left zero
then suffice. Lower forcings are evaluated first. For fractions the
chosen inverses must also be defined on both diagonals. The block
product and inverse rules give entries in \(D(s)\), and in \(B(s)\)
for expressions from \(B\).

A common domain imposes these conditions on a fixed finite list
of representatives, possibly including extra expressions. They hold
generically at every sufficiently divisible size. At such left sizes
the generic identities on block triangular tuples identify the mixed
blocks wherever the representatives are defined. Sums and products
from the list introduce no further inverse domains.

We take the quotient entrywise by finite sums of elements of \(D\)
times functions in \(K(s)\). Write \(\delta f\) for the marked arrays over all
letters at the specified probe. This quotient is a left \(D\)-space and
a right \(K(s)\)-space. We have
\begin{equation}\label{eq:mark}
\delta(fg)=f\,\delta g+(\delta f)g(M),\qquad
 \delta R=0,\qquad V_f=f I+\sum_a M_a\partial_a f ,
\end{equation}
where the last formula follows at ordinary probes by separating the
first observed letter. We call a discarded sum separated. Its Laurent
coefficients have finite \(K\)-span. Regular series have separated
arrays by their finite representations.

For later use, a marked entry in \(B(s)\) modulo separated terms
admits a local matrix identity. A common power of \(s\) clears the
poles at zero of the entry and the scalar functions in the separated
sum. We write the remaining lower fraction as \(L(s)^{-1}P(s)\) with a
left polynomial denominator. If \(\nu\) is the order of \(L\)
at zero, regularity of the fraction forces \(s^\nu\) to divide \(P\)
as well.
After cancellation the denominator has invertible constant term in
\(B\). Left multiplication by this denominator clears the fraction
on a common matrix domain for the finitely many coefficients and
the inverse of its constant term.

An element \(d\in D\) is \emph{invisible} if \(\delta d=0\) at every
rational right tuple on a common domain, allowing a fixed finite
list of extra expressions imposing domain conditions. We record
two details about specialization.

\begin{enumerate}
\item In a separated sum with linearly independent scalar functions,
  interpolation at finitely many good scalar values of \(s\)
  recovers the fixed coefficients, even with finitely many exclusions.
  This follows from independence of the functions over an infinite
  field. Thus a left specialization where the mixed expression is
  defined generically in \(s\) retains separation, by choosing the
  interpolation points good for this specialization. In using the
  assertion at a free expansion center one may require the mixed
  operators there to be invertible at the interpolation points.
\item An ordinary right probe outside the fraction domains can be
  repeated on diagonal blocks to a common size and perturbed by
  \(tN\). With \(t\) reserved outside the finite data and
  \(K=k_0(t)\), we may choose \(N\) over the infinite field \(k_0\),
  since only finitely many nonvanishing conditions are required. Write
  \(D_{k_0},B_{k_0}\) for the rings built over \(k_0\).
  For expressions over \(k_0\) we use the ordered embeddings
  \[
  \begin{aligned}
       D_{k_0}(t)(s)&\hookrightarrow D_{k_0}(s)((t)),\\
       B_{k_0}(t)(s)&\hookrightarrow B_{k_0}(s)((t)).
  \end{aligned}
  \]
  Indeed, expand the coefficients of a nonzero polynomial denominator
  in \(s\) as Laurent series in \(t\). At the lowest order \(\nu\)
  the coefficient \(L(s)\) is a nonzero polynomial in the central
  variable \(s\). Factoring \(t^\nu L(s)\) on the left leaves a
  series with constant term one. It admits a geometric inverse, while
  \(L(s)\) is invertible in the corresponding division ring of fractions
  in \(s\). Thus each principal part in \(t\) is finite.

  If a difference in \(D_{k_0}(t)(s)\) is separated over \(K\),
  interpolate at good values of \(s\) in \(k_0\) as above. This
  writes it as a finite sum of \(d(t)c(t,s)\) with
  \(d(t)\in D_{k_0}(t)\) and \(c(t,s)\in k_0(t)(s)\).
  Its \(t^0\) coefficient is separated over \(k_0\), since each
  product contributes a finite convolution of coefficients in
  \(D_{k_0}\) and \(k_0(s)\).
\end{enumerate}

\paragraph{A criterion for descent.}
Suppose \(f\in H\) and at every such perturbation of each ordinary
probe its marked arrays are in \(B_{k_0}(t)(s)\) modulo separated
terms. Then \(f\in E\). The order matters. Extracting \(t^0\)
first with \(s\) rational gives \(s^{-1}\) for \((s-t)^{-1}\), whereas
expanding first in \(s\) would give zero upon extracting \(t^0\)
coefficientwise. The ordinary mixed systems for \(f\) are regular at
\(t=0\), so extraction recovers their values at the repeated probe.
The lower fraction contributes an element of \(B_{k_0}(s)\) even
when its factors have poles.

We restrict to one diagonal copy before expanding in \(s\). By \eqref{eq:mark}
the coefficients of \(V_f\) lie in \(B_{k_0}\) up to a fixed
finite-dimensional error for this probe, including the term \(fI\).
Combinations killing that error are ordinary series in \(B\), hence
in \(E\) by Lemma~\ref{lem:intersection}. This gives finite span
modulo \(E\) for each reversed polynomial block, as required
by \eqref{eq:detect}. We can include any prescribed finite data in
\(k_0\) by reserving \(t\) last.

\section{Separation of shortest lists}\label{sec:short}

The first lemma excludes a left relation with coefficients in
\(D_0\). The second detects a right multiplier from its effect on
mixed blocks modulo the lower ring. Neither lemma assumes \beprop{}
for \(G\). We use the word-column lemma at the level of regular
coordinates.

\subsection{The dimension increment}\label{sec:increment}

For a finite list in a class \(J=H\) or \(G\), choose a shortest
list \(Y_1,\ldots,Y_r\) in the same class generating it by left
regular combinations modulo \(R\). The minimum ranges over arbitrary
replacement generators in the class.
For every finite-dimensional \(U\subset J\),
\begin{equation}\label{eq:expand}
\dim(U+\textstyle\sum_a D_a U+\langle Y_i\rangle)
                       \ \ge\ \dim U+r.
\end{equation}
Indeed the \(Y_i\) are scalar independent. If \(d\) dimensions of
their span lie in \(U\), let \(l\) vectors \(Z\) complete a basis
of \(U+\langle Y_i\rangle\) to one of the left-hand space.
The prefixed scalar derivative system expresses a basis of \(U\)
as regular terms plus \emph{proper} regular combinations of \(Y,Z\).
After a scalar basis change the first \(d\) entries of \(Y\) lie in
\(U\). Solving for them uses the inverse of identity minus a proper
matrix. This leaves \(r-d+l\) generators, so \(l\ge d\) by minimality.
The dimension increment is \(r-d+l\), proving \eqref{eq:expand}.
For \(m\) coordinate copies the increment is at least \(mr\).
Projection onto one component gives the first increment. Its kernel
contains the corresponding sum for the kernel of the projection
on \(U\), giving the assertion by induction. The reflected form uses
right generators and \(R_a\).

We also use \eqref{eq:expand} in \(H/E\) for a shortest list in
\(H\) generating a prescribed finite list by \emph{right} regular
combinations modulo \(E\). The reflected proof works in the quotient, since
\(R_a\) acts there and the scalar letter system can be solved on
lifts with the errors in \(E\). In particular the lower space in this
argument need not be finite dimensional.

We will compare these increments before and after specialization.
Suppose a space of dimension \(d\) is spanned over \(k_0(t)\) by
vectors in word coordinates
rational in \(t\), each with a uniform lower bound on valuations across
its coordinates. There is a basis integral at zero with independent
reductions. The uniform lower bounds on basis vectors bound the
valuations of full minors below. Normalizing a nonzero minor of
least valuation to the identity gives integral entries by Cramer's
rule. Dimensions of spans of integral vectors cannot increase on
reduction. The same argument applies to an array of regular coordinates
representing vectors in a quotient, provided the coordinate map stays
injective on reduction. We specify that map below.

\subsection{Left coefficients from the letters}

\begin{lemma}\label{lem:left}
For a shortest list \(Y\)
in \(G\) as in \eqref{eq:expand}, the elements \(1,Y_1,\ldots,Y_r\) are left
independent over the division ring \(D_0\) generated by the letters.
\end{lemma}

\begin{proof}
A nontrivial relation would cost one dimension in \eqref{eq:expand}.
Viewing \(Y\) as a column, suppose \(dY=d_0\) with \(d,d_0\)
over \(D_0\), \(d\ne0\). At a common center \(T_a=tN_a\) of size
\(m\) with \(d(T)\ne0\) we expand at \(T_a+x_a I_m\). Here
\(t\) is fresh and \(N\) is chosen over the field omitting \(t\).
The expansion respects the relation. For each word in \(x\), its
coefficient is obtained on a triangular chain with center \(T\) along
the diagonal and identity bridges for the consecutive letters. All
diagonal inverse domains hold, and the mixed grammar systems are
invertible by triangularity and the test at \(t=0\).
Since \(d,d_0\) are fractions of letters, unit inversion gives
regular expansions for both. Let \(c\) be a row of the expanded
\(d\) with \(c(e)\ne0\) and \(Y'\) the shifted \(Y_i\) stacked
in an \(mr\)-by-\(m\) array. Then \(cY'\) is the corresponding
row of the expanded \(d_0\), hence regular. The rows
\[
             P_v=\sum_{v=p u}c(p)D_u Y'
                  =D_v(cY')-(D_v c-c(v))Y'
\]
have finite span \(U\). Also \(P_{va}=D_a P_v+c(va)Y'\), and
\(P_e=c(e)Y'\) gives one dependence. Thus the sum of \(U\), its
derivatives and the rows of \(Y'\) has dimension at most
\(\dim U+mr-1\). In the formula for \(P_v\), the value \(c(v)\) stands for a
row supported at the empty word. Thus finite span uses only regularity
of \(c,cY'\), without any rank assumption on \(Y'\). Each \(P_v\)
has bounded pole order in \(t\) across its coordinates, since the
sum over prefixes of \(v\) is finite and \(Y'\) is integral.

We now reduce over the field \(k_0\) omitting \(t\).
Each basis reduction is in \(G\), since only finitely many
Taylor coefficients of shifted ordinary series and their fixed quotients
enter. At \(t=0\) the rows of \(Y'\) are the coordinate copies of
the original \(Y\). Extending back to \(K\) preserves scalar ranks by
finite minors. This contradicts \eqref{eq:expand}.
\end{proof}

\subsection{Right coefficients detected by a marked letter}

In the next argument the unknown multiplier can be an arbitrary
fraction over \(G\). We keep the unread letters fixed while changing
the center on the suffix side. This asymmetry allows us to reduce an
independent coordinate system modulo \(E\) at the original center.

\begin{lemma}\label{lem:right}
Let \(J\) be a shortest row of right regular generators in \(H\)
modulo \(E\) for a prescribed finite list. For a column \(d\) over
\(D\) suppose that, at all rational right tuples on common domains as in Section~\ref{sec:mixed}, the
entries of
\begin{equation}\label{eq:obs}
(\partial_a J)d(M)
\end{equation}
belong to \(B(s)\) modulo separated terms, for every \(a\).
Then \(d=0\).
\end{lemma}

The important feature of \eqref{eq:obs} is that it places no condition on other
entries of a matrix inverse used to represent \(d\).

\begin{proof}
Suppose \(d\ne0\). We fix a reflected column \(h'\) for \(J\),
independent over regular left coefficients modulo \(E\), with
\(R_b h'=B_b h'+g_b\), \(B_b\) regular and \(g_b\in E\).
After choosing these presentations, the representatives of \(d\)
and the finite list of extra domains, we reserve \(t\) and write
\(K=k_0(t)\). As in Lemma~\ref{lem:left}, there are matrices \(N_a\)
of a common size \(m\) over the infinite field \(k_0\) such that
\(T_a=tN_a\) lies in the required domains and \(d(T)\ne0\).
The suffix observation at this center is
\[
             V_J(T+x I)=\sum_u(R_u J)(T+x I)_u,
\]
where only the matrix spelling \(u\) is evaluated at \(T+x I\).
We interpret this sum \(t\)-adically and multiply on the right by
\(\widehat d=d(T+x I)\), contracting the \(J\) index. Let \(c(v)\)
be the stacked coefficients of an output column of \(\widehat d\)
with \(c(e)\ne0\). Denote the corresponding column coefficients
of the product by \(P_v\), of height \(m\).
Write \(J^*\) for the horizontal concatenation of the blocks \(J_i I_m\).
With the center matrices acting on the left matrix index put
\begin{equation}\label{eq:shift}
\Lambda P=P-\sum_b T_b R_b P,\qquad
 \Lambda P_e=J^*c(e),\qquad
 \Lambda P_{av}=R_a P_v+J^*c(av).
\end{equation}

The empty observed suffix contributes \(J^*c(av)\). For a nonempty
suffix, a first center choice contributes to \(\sum_b T_b R_b P_{av}\),
even if all retained letters come from \(\widehat d\). A first retained
letter \(a\) contributes \(R_a P_v\). The quotients act only on the
unread word. Moving the center sum to the left gives~\eqref{eq:shift}.

\emph{The domain of the inverse.} We work first with unread series
over \(k_0((t))\) whose coefficient valuations have a common lower
bound. For the uniform \(t\)-adic topology this space is complete.
The operator \(\sum_b T_b R_b\) raises the bound
by at least one, so the geometric sum inverts \(\Lambda\) there.
The restriction matters. For a single letter \(b\) and \(T_b=t\),
the regular series \((1-t^{-1}b)^{-1}\) lies in the kernel of
\(I-tR_b\) and has no such bound.

\emph{Membership in the layer.} For a fixed retained word \(v\),
its coefficient in \(V_J(T+xI)\) is the first-to-last
block on a chain of \(|v|+1\) vertices with diagonal \(T\) and
consecutive identity bridges spelling \(v\). This is an ordinary
right probe in \(t\) on the unshifted presentation. Indeed, splitting
at the first observed letter in the reflected equations for \(h'\)
gives a linear system for its weighted right quotients. The terms
retaining \(h'\) have regular left multipliers \(B_b\) and scalar
chain entries. Terms crossing into \(B_b\) use only the scalar
evaluation of \(h'\) and weighted quotients of regular series.
The weighted quotients of \(g_b\) are lower. At \(t=0\) the chain
is strictly triangular, so flattening gives a regular matrix inverse.
Thus the block is a regular left combination of \(h'\) plus a
lower series over \(k_0(t)\).

For \(P_v\) we sum these blocks over prefixes of \(v\), multiplying
by the corresponding suffix coefficients of \(\widehat d\).
Their entries are rational functions of \(t\), by triangular
evaluation with the same diagonal domain. The unshifted blocks are
integral at zero. The finitely many cuts therefore give \(P_v\in H\)
and a pole bound uniform in the unread word for this \(v\).
No uniform bound in \(v\) is needed.

Modulo \(E\), the quotient \(R_b\) on left coordinates acts by
right multiplication by \(B_b\). Differentiating the regular
coefficient contributes only a regular remainder. Hence on an
\(m\)-row coordinate array the operator for \(\Lambda\) is
\[
                     Z\longmapsto Z-\sum_b T_b Z B_b .
\]
Since the \(T_b\) have central entries, flattening gives right
matrix multiplication with regular inverse integral in \(t\) and
equal to the identity at \(t=0\). Thus \eqref{eq:shift} bounds
coordinate poles uniformly in the unread word for each fixed \(v\).
Its additive errors after inversion belong to the single finite
span of the transformed columns of \(J^*\), regardless of the
coefficients \(c(av)\).

\emph{Finite span of the coordinates.} For a right polynomial-block probe \(A_a(s)\) use
\(M_a=T_a\otimes I+I_m\otimes A_a(s)\).
Ordering the blocks by the acyclic edges of \(A(0)\) leaves copies
of the common center on the diagonal. Thus every chosen inverse
is defined there. The mixed systems at left zero
are invertible there by specialization of the grammar operators at
\(t=0\). At each fixed order of \(s\) only finitely many retained
letters occur, even if the probe coefficients depend on \(t\).
The finite-chain calculation therefore identifies the weighted
\(P\)-sum with the corresponding column of \(V_J(M)d(M)\).
Here \(V_J=J I+\sum M_a\partial_a J\) by the rational mixed identity.
The contribution \(J I\,d(M)\) is separated. By \eqref{eq:obs}
the other terms belong to \(B(s)\) modulo separated terms.
Every coefficient of the weighted sum lies in \(H\). Combinations
annihilating the finite span of separated coefficients have values
in \(B\), hence in \(E\) by Lemma~\ref{lem:intersection}.

This gives finite coordinate span separately on the reversed
polynomial blocks. Indexing by \(P_{\bar v}\) turns prepending
into appending. Transposition and word reversal of the regular
coordinates turn right multiplication into left multiplication.
With the fixed error space above, the word-column lemma now gives
finite span \(U\) of the \(P_v\) modulo \(E\).

Now \eqref{eq:shift} implies
\begin{equation}\label{eq:shiftbound}
\dim\big(\Lambda U+\textstyle\sum_a R_a U+
              \langle J^*_{\rm columns}\rangle\big)
                         \le \dim U + m|J|-1
\end{equation}
in this quotient. Indeed the \(R_a U\) lie in the other two spaces.
The map from \(U\oplus K^{m|J|}\) summing the two contributions
has a nonzero kernel vector by the equation at \(e\) and \(c(e)\ne0\),
even if both images vanish. In the regular left coordinates for \(h'\)
we use the integral basis convention. Reduction stays injective on
the normalized basis since \(h'\) is unshifted and independent
modulo \(E\) over \(K\).
A reduced coordinate is regular. For clarity, a regular series over
\(k_0(t)\) integral at every word has finite Hankel rank after reduction,
by the vanishing minors of its Hankel matrix. Finite Hankel rank gives
a finite quotient representation by taking a basis of residuals.
On the coordinate space the \(R_b\) matrices have no \(t\) dependence,
so \(\Lambda\) reduces to the identity. Inequality \eqref{eq:shiftbound} therefore
contradicts the direct-sum reflected \eqref{eq:expand} in \(H/E\).
\end{proof}

\section{Separating families over the lower division ring}\label{sec:families}

Even a single probe can see exponentially many independent
lower-level residuals. To make the example in Section~\ref{sec:context}
precise, put \(Q_c=\sum_{j\ge0}c^j d^j\) and use the scalar probe
\(M_d=s\), \(M_a=M_b=M_c=0\). For \(v\in\{a,b\}^n\) the marked
array at \(d\) is
\[
 \partial_d D_v(S_1Q_c)=\sum_{j\ge0}s^j (D_v S_1)c^{j+1}Q_c .
\]
Indeed disjointness of the alphabets gives
\(R_{d^{j+1}} Q_c=c^{j+1}Q_c\) with all removed letters in the
second factor. A nonzero scalar combination
of the \(D_v S_1\) has a least nonzero word length, by the identity
matrix in the introduction. After multiplication by \(c^{j+1}Q_c\)
that length increases strictly with \(j\). Thus no nontrivial
combination of these arrays is separated. This gives \(2^n\)
independent observations even in characteristic two.

We will instead bound the dimension of the leading coefficients
\emph{modulo} lower contributions. The same error space must work
before any probe is chosen.

Indices have nonnegative integer costs. A family is \emph{small}
if the \(K\)-span of its values through cost \(n\) has dimension
\(O(n+1)\). We treat arrays entrywise and work in the right
\(D\)-space of families modulo small families. A \emph{lower generator}
is a family with values in a fixed finitely generated \(K\)-subalgebra
of \(B\). The algebra may depend on the family. There is no degree
limit. Let \(\mathcal N\) be the right \(D\)-span of lower generators.

Two elementary rules justify the use of this space.
\begin{itemize}
\item A fixed \(K\)-linear map on the values preserves smallness.
  Examples include right multiplication by a fixed element of \(D\)
  and mixed observation on a finitely generated algebra at a common
  domain.
\item At a fixed common probe, \(\delta b\) for a lower generator \(b\)
  is a sum of finitely many lower generators multiplying fixed arrays
  on the left. To see this, take an observed entry \(\eta\in B(s)\)
  of a fixed generator of the lower algebra. A \emph{left}
  denominator gives \(p(s)\eta=q(s)\), with \(p,q\in B[s]\) and
  \(p(s)=\sum_{i=0}^m p_i s^i\), \(p_m\ne0\). Since \(q(s)s^j\)
  is separated, taking classes gives the recurrence
  \[
      [\eta s^{m+j}]
        =-\sum_{i=0}^{m-1}p_m^{-1}p_i[\eta s^{i+j}],
        \qquad j\ge0 .
  \]
  Only the central \(s\) passes through \(\eta\). The shifts thus
  span a finite left \(B\)-space, zero if \(m=0\). Right multiplication
  by a nonzero scalar polynomial preserves this span and is injective
  because its inverse acts on the ambient quotient. It is therefore
  onto, so all scalar rational multipliers preserve the span. In
  differentiating words in the generators by \eqref{eq:mark}, right scalar
  multipliers come from products and sums of a \emph{fixed finite} list
  of scalar matrix entries. Their actions use only the entries of
  finitely many matrices over \(B\). This proves the rule, including
  the finite generation requirement.
\end{itemize}

\begin{lemma}[Separation of families]\label{lem:family}
Let \(x_i\), \(0\le i\le r\), be families with \(x_{i,v}=h U_{i,v}\), for a fixed row \(h\) in \(H\), where the columns
\(U_{i,v}\) are sums of products of \(O(n+1)\) members of a fixed finite
regular list with scalar coefficients for indices of cost at most \(n\). If
\begin{equation}\label{eq:mixed}
\sum_i x_i Y_i^+ \in\mathcal N,
\end{equation}
where \(Y^+=(1,Y_1,\ldots,Y_r)\) is as in Lemma~\ref{lem:left}, then each
\(x_i\) is small modulo \(E\) in the ordinary word space.
\end{lemma}

\begin{proof}
\emph{Fixing the error before choosing a probe.}
Let \(z_j\) be representatives from the \(x_i\) of a right
\(D\)-basis of their span modulo \(\mathcal N\). For each \(x\)
in the given list we have
\begin{equation}\label{eq:rel}
x=\sum_j z_j d_j+\sum_l b_l q_l+e',
\end{equation}
where \(d_j,q_l\in D\), the \(b_l\) are finitely many lower generators
right independent over \(D\) modulo small families, and \(e'\) is small.
The difference in \eqref{eq:rel} represents \(e'\), so one finite
list of domains suffices for every index. We will show that each
combination of \(x_v\) in the kernel of the following map is lower,
whichever probe we use. On finitely supported combinations of
indices in \(I\) the map is
\[
     \varepsilon_x:K^{(I)}\longrightarrow D,\qquad
     \gamma\longmapsto\sum_{v\in I}\gamma_v e'_v .
\]

\emph{First projection over \(D\).}
Fix any rational right tuple \(M\) on this common domain. Write \(\mathcal O\)
for the space of
marked arrays modulo separated sums at \(M\). Each \(\delta x_i\)
is small. Its entries come from \((\delta h)U_{i,v}(M)\), whose scalar
multipliers have a common denominator to power \(O(n+1)\) and numerator
degrees \(O(n+1)\). This also applies to the \(z_j\).
In the derivative of \eqref{eq:rel} given by \eqref{eq:mark}, the terms
\((\delta z_j)d_j(M)\) and \(\delta e'\) are small. Under any left
\(D\)-linear coordinate \(\lambda\) on \(\mathcal O\), the terms
\(b_l\,\delta q_l\) and \((\delta b_l)q_l(M)\) give families in
\(\mathcal N\) by the two rules above. Thus
\begin{equation}\label{eq:projectionD}
   \sum_j z_j\,\lambda(\delta d_j)\in\mathcal N,
   \qquad \lambda:\mathcal O\longrightarrow D
       \quad\text{left \(D\)-linear}.
\end{equation}
Right independence of the \(z_j\) forces each coordinate to vanish.
The left coordinates separate points by extension of a basis.
Thus each \(d_j\) is invisible. With an empty basis this conclusion
is vacuous.

\emph{Second projection over \(B\).}
We now use the differentiated equality \emph{before} applying
any \(D\)-coordinate. Invisibility leaves
\[
   \sum_l b_l\,\delta q_l+\sum_l(\delta b_l)q_l(M)
     =0\pmod{\text{small arrays}} .
\]
Over \(B\), let \(\mathcal O_B\) be the image in
\(\mathcal O\) of arrays over \(B(s)\), and let \(\pi_B\) be the
quotient by this left \(B\)-subspace. The second sum maps to zero,
since \(q_l(M)\) has scalar entries in \(K(s)\). As \(b_{l,v}\in B\),
we obtain for every left \(B\)-linear coordinate \(\mu\)
\begin{equation}\label{eq:projection}
   \sum_l b_l\,\mu\bigl(\pi_B(\delta q_l)\bigr)
       =0\pmod{\text{small families}},
   \qquad \mu:\mathcal O/\mathcal O_B\longrightarrow B .
\end{equation}
Right independence of the \(b_l\) over \(D\) implies independence
over \(B\), so \(\delta q_l\in\mathcal O_B\) for every \(l\).

At a perturbation of Section~\ref{sec:observe} we need the more
precise conclusion over \(B_{k_0}(t)\). We reserve \(t\) after fixing
the algebra generators, presentations and probe data. Products of
the lower generators and their scalar combinations now have values
in \(B_{k_0}(t)\), even for index-dependent scalars in \(K=k_0(t)\).
The same second projection works over this division ring with the
image of \(B_{k_0}(t)(s)\) as the subspace to remove. This is what
permits expansion in \(t\) with \(s\) still rational.

\emph{Recovering coefficients over \(D_0\).}
We prove that every \(d_j\) in \eqref{eq:rel} actually belongs to \(D_0\).
Let \(J\) be a shortest right list for the \emph{fixed row} \(h\)
modulo \(E\), and write \(h=J L+u\) with \(L\) regular and \(u\in E\).
Then
\[
                 z_{j,v}=J W_{j,v}+u_{j,v},\qquad
                 x_v=J W_{0,v}+u_{0,v},
\]
with regular \(W\)'s and lower-generator \(u\)'s in \(E\).
For \(\gamma\in\ker\varepsilon_x\), write \(y^*=\sum_v\gamma_v y_v\)
for each combined value. We differentiate the exact equality
\(x^*=\sum_j z_j^*d_j+\sum_l b_l^*q_l\).
Because the \(d_j\) are invisible and \eqref{eq:projection} puts the other differentiated
coefficients in the lower observation space, we get
\[
           (\partial_a J)\Big(\sum_j W_j^* d_j-W_0^*\Big)(M)
                        \in B(s)\pmod{\text{separated}} .
\]
Here the regular multipliers have separated blocks, and \(u_{j}^*\)
and \(b_l^*\) are lower. The same finite domain list works for
every combination, enlarged once to include the presentation of
\(J\) and the regular multipliers. Lemma~\ref{lem:right} gives
\(\sum_j W_j^* d_j=W_0^*\). The rows of these systems, as the
combination varies, have full column rank over \(D\). Otherwise
a nonzero column \(p\) annihilates all of them on the homogeneous side.
Then \(\sum W_{j,v}p_j\) factors \(K\)-linearly
through \(\varepsilon_x\), so is small on
every cost filtration. Left multiplication by \(J\) preserves
smallness, while \(\sum_j u_{j,v}p_j\) represents a family in
\(\mathcal N\). This would put \(\sum_j z_jp_j\) in \(\mathcal N\),
contrary to independence. For a nonempty basis finitely many rows
therefore give an invertible square minor. The entries and right
sides are regular, so elimination over \(D_0\) yields the unique
solution over \(D\).

\emph{Descent to ordinary series.}
For the \(x_i\) in \eqref{eq:mixed}, each basis coefficient gives
a left relation on \(Y^+\) over \(D_0\). Lemma~\ref{lem:left} forces every coefficient to be zero,
so the basis is empty. Fix \(x\) and \(\gamma\in\ker\varepsilon_x\).
Then \(f=x^*\in H\) and \(f=\sum_l b_l^* q_l\). For each ordinary
probe reserve \(t\) after fixing these finite data, including
\(\gamma\). By \eqref{eq:mark} and the second projection
\eqref{eq:projection}, the marked arrays of \(f\) at each perturbation
are in \(B_{k_0}(t)(s)\) modulo separated sums. The ordered extraction
in Section~\ref{sec:observe} gives \(f\in E\).

Thus the kernel used for all probes is that of the single original
error map \(\varepsilon_x\). On the subspace \(V_n\subset K^{(I)}\)
supported at cost at most \(n\) we have
\[
  \operatorname{codim}_{V_n}(V_n\cap\ker\varepsilon_x)
       =\dim_K\varepsilon_x(V_n)=O(n+1)
\]
by smallness of \(e'\). This bounds the span of the \(x_v\) modulo
\(E\) without intersecting probe-dependent exceptional subspaces,
even if infinitely many indices have the same cost.
\end{proof}

The projection over \(B\) in \eqref{eq:projection} allows the lower
products to have large observations. Only the coefficients of the
independent leading families have to lie in \(D_0\). For the other
multipliers \(q_l\) the argument uses their marked blocks alone.

There is also a formulation using matrix representatives. The map
from \(G\) into \(D\) preserves \(1\) and extends \(K\)-linearly to
the full space of series by extending a basis. Only its restriction
to \(G\) is used. Every element of \(D\) has a fraction representative
by construction, and a representative of zero vanishes wherever it
is defined, by generic equality and specialization. These are the
representation hypotheses for the division-ring formulation of
Lemma~\ref{lem:family} in the formalization. The decision procedure
needs no such map as input.

\section{Repeated cuts and the leading coordinates}\label{sec:restart}

For a proper series \(X\), a derivative of \(T=(1-X)^{-1}\)
satisfies \(D_aT=(D_aX)T\). Each time a factor ends, a new copy
of the same series becomes available. We encode these returns by a
finite list of rows. We then prove linear growth only for combinations
whose entire output vanishes.

\subsection{A joint presentation for the tails}\label{sec:tail}

Write \(H E\) for finite sums of products with one member of each
class, including \(E\) itself. Every finite list in \(G\) is represented
by rows \(q T\), with \(q\in H E\) entrywise and
\begin{equation}\label{eq:tail}
\begin{gathered}
 T=\epsilon+P T,\qquad T_0=1,\qquad
 \epsilon=(1,0,\ldots,0)^{\mathsf t},\\
 P(e)=0,\qquad P_{0,*}=0,\qquad P\in H E .
\end{gathered}
\end{equation}
The representation over \(H\) in Section~\ref{sec:division}
gives this form after normalization by the inverse constant matrix,
subtraction of the empty values and adjunction of \(1\).
For the existence argument we may assume that the entries of
\(T\) are left independent over \(E\). Indeed, if
\(L T=0\) with \(0\ne L\) over \(E\), take a shortest word \(v\)
with \(L(v)\ne0\). All shorter prefixes give zero rows, so
\(0=D_v(LT)=(D_v L)T\). At the empty word this gives
\(L(v)\epsilon=0\), hence a nonzero entry of \(L(v)\) must occur
outside slot zero. The corresponding entry of \(D_v L\) is a unit.
Solving for that tail over \(E\) and substituting in the other rows
and outputs removes its slot. The remaining system still has
form \eqref{eq:tail}, since \(P\) is proper and \(H E\) is a right
\(E\)-module. In the algorithm we enumerate and check possible substitutions
of this kind.

For a finite list of rows \(q\) and the rows of \(D_aP\), we fix
decompositions in \(H E\). It is their \(H\) factors that enter the
joint presentation \(h^0\) in \eqref{eq:affine}. The product rule
places the crossing terms in \(E\). The first reduction in
Section~\ref{sec:errors} makes \(h^0\) right independent over \(R\)
modulo \(E\), absorbing the lower remainders. We keep this regular
coordinate system for growth estimates. For uniqueness we also
perform the second reduction over \(E\), obtaining
\[
 h^0=h U+u,\quad D_a h=h A_a+b_a,\quad A_a,b_a,U,u\in E ,
\]
where \(h\) is a subrow independent over \(E\) modulo \(E\).
Thus the first presentation has regular letter matrices. The reduced
ones may be in \(E\). We represent a row \(q=h C+L\), with
\(C,L\) over \(E\), by \(m=(C,L)\). Its leading coordinate and
output are \(\pi m=C\) and \(\mathcal F(m)=(h C+L)T\).
The state space for these data consists of all such pairs.

\subsection{Pair updates and restarts}

Define the \(K\)-linear updates \(\Phi_a\) by
\begin{equation}\label{eq:update}
\begin{split}
 t(m)&=q(e),\qquad q_{\rm new}= D_a q+t(m)D_a P,\\
 C_{\rm new}&= A_a C+J_a(t(m)),\\
 L_{\rm new}&= D_a L+h(e)D_a C+b_a C+I_a(t(m)),
\end{split}
\end{equation}
where \(tD_aP=h J_a(t)+I_a(t)\) is obtained from the fixed
decompositions. In particular \(J_a,I_a\) have finite-dimensional
images. Then \(\mathcal F(\Phi_a m)=D_a\mathcal F(m)\) by \eqref{eq:tail}.
Indeed \(D_a T=(D_a P)T\) because \(P(e)=0\). The term \(tD_aP\)
is the contribution of all cuts that restart a tail. Write
\(\Phi_w\) in update order. The scalar row \(t(\Phi_w m)\) is the
word coefficient at \(w\) of
\begin{equation}\label{eq:responses}
q(I-P)^{-1}.
\end{equation}
Only contraction with \(\epsilon\) gives the output. The full row
records every possible restart, since its derivative is
\((D_a q+q(e)D_aP)(I-P)^{-1}\) and its empty value is \(q(e)\).
Its entries belong to \(G\).

Put \(\mathcal K=\ker\mathcal F\). This is invariant under \(\Phi_a\).
On \(\mathcal K\) the map \(\pi\) is injective since \(L T=0\)
implies \(L=0\). For a finite list of starting pairs let \(W_n\)
be the scalar span of all their \(\Phi_w\)-images through length \(n\).

\begin{lemma}[Growth in the kernel]\label{lem:leading}
For any such fixed finite list,
\begin{equation}\label{eq:growth}
\dim \pi(W_n\cap\mathcal K)=O(n+1).
\end{equation}
\end{lemma}

\begin{proof}
Lemma~\ref{lem:family} controls products of regular entries, so
we return to the original coordinates. Our indices are combinations
of images through a given length cutoff whose \emph{entire output
series} vanishes. The cutoff is their cost. Individual images may
have nonzero output. Since \(h\) is a subrow of \(h^0\), padding
\(C\) with zero rows lifts each initial pair. With the original
decompositions of \(D_aP\), both presentations in \eqref{eq:update}
give the same \(q\) at every step and hence the same restart \(q(e)\).
By independence the reduced column is \(UC^0\). Before reduction
we have
\[
                           C^0_v=\sum_\alpha B_{\alpha,v} E_\alpha,
\]
with fixed rows \(E_\alpha\) over \(E\) from the initial and restart
columns, and regular columns \(B_{\alpha,v}\) built by sums of products
of \(O(n+1)\) fixed regular entries. This follows by iterating the
second line of \eqref{eq:update} before reduction. The original remainder entries \(L_v^0\)
are lower generators in \(E\), by the finitely generated derivative
algebras of Section~\ref{sec:basic}.

Let \(Y\) be a shortest generating list in \(G\) on the left modulo
regular series for the fixed \(E_\alpha T\). Write
\(E_\alpha T=\sum_i R_{\alpha i}Y_i^+\) with \(R_{\alpha i}\)
regular, including the slot \(1\). The zero identities give
\[
          \sum_i h^0\Big(\sum_\alpha B_{\alpha,v}R_{\alpha i}\Big)
                    Y_i^+ = - L_v^0 T.
\]
The right side belongs to \(\mathcal N\) without any degree bound
on the lower remainders. Lemma~\ref{lem:family} bounds the left
factors modulo \(E\). Regular independence of \(h^0\) transfers
this bound to each column in parentheses, hence to their finite
direct sum. Every combination killing these columns kills \(C^0_vT\),
and thus \(C^0_v\) row by row by left independence of \(T\) over
\(E\). Applying \(U\) proves \eqref{eq:growth}. The intersection
with \(\mathcal K\) precedes the projection. The estimate gives
no bound on arbitrary residual ranks.
\end{proof}

\section{Canceling restarts on a polynomial block}\label{sec:cancel}

Lemma~\ref{lem:leading} bounds the leading coordinates of the reachable
space intersected with the kernel. To use it for products of the
\(A_a\), we suppress every restart for the next \(n\) letters.
Although there are exponentially many continuations, the rank of
these conditions on a fixed polynomial block is only linear in \(n\).

\subsection{The submodule of columns with linear growth}\label{sec:gap}

Stacking the columns of \(C\) gives a column of height \(d\) on which
block diagonal copies of \(A_a\) act, still denoted by \(A_a\). Let
\[
 S_0=\{c\in E^d:\ \dim_K\langle A[w]c:|w|\le n\rangle=O(n+1)\}.
\]
This is a right \(E\)-module by linearity and associativity.
Each letter preserves it by shifting the cutoff by one. We show it
is a direct summand with a finite basis. We select columns of \(S_0\)
with maximal independent empty values and pivot rows whose constant
minor is invertible. For any column in \(S_0\), unit inversion in
\(E\) clears the pivot rows by a combination of the selected columns.
The remainder is proper by maximality. For a proper column \(c\),
\(R_b(A[w]c)=A[w]R_b c\). Thus if the remainder were nonzero, removing
the last letters of a shortest witness while the remainder is proper
would keep it in \(S_0\) with zero pivot rows until its empty value
became nonzero, a contradiction.

Completing the empty values by constant columns gives an invertible
basis matrix over \(E\). The restriction and quotient matrices and
the projected error entries therefore still have rational evaluations.
An operator on \(S_0\) is determined by its values on the
selected columns. Each image family has linear growth, so the restricted algebra
does too, including when \(S_0=0\).

\paragraph{A uniform gap.}
If for some \(c\ne0\)
\begin{equation}\label{eq:gap}
\dim_K\langle A[w]c:|w|\le n\rangle\le C(n+1)
\end{equation}
at a single sufficiently large \(n\) depending only on \(C,d\), then
\(c\in S_0\). On the right \(B\)-span of its orbit, a basis
can be chosen at word lengths at most \(d\), by successive spans.
Through length \(n-d\) the algebra there has dimension at most
\(d C(n+1)\), since the images of the basis determine an operator.
In length-lexicographic order we retain a word if its operator lies
outside the span of earlier operators. The retained language is
factorial, since replacing a factor by earlier words decreases the
order in every context, also with reversed multiplication.
If there were at least \(j\) words at every length \(1\le j\le n-d\),
we would have
\((n-d)(n-d+1)/2\le dC(n+1)\), which fails for large \(n\).

For clarity, a factorial language with fewer than \(j\) words at
some length \(j\) has at most linear cumulative growth. Each bi-infinite
string of allowed factors has period at most \(j\). Indeed, on a bi-infinite string the numbers of distinct factors
of consecutive lengths are nondecreasing, starting with one empty
factor. Strict increase through length \(j\) is impossible. Equality
at one step forces unique extensions on both sides, so shifting
permutes the factors at the shorter length. Each orbit has size at
most \(j\).
For blocks of fixed length \(>j^2+1\), all blocks with arbitrarily
long simultaneous contexts on the two sides occur on such strings
by finite branching. There are finitely many blocks, so one context
threshold works. Consecutive deep blocks agree on an overlap longer
than the product of the two periods. This covers a common multiple
of the periods, so their periodic extensions coincide everywhere.
Apart from bounded ends the word lies on one of finitely many
periodic strings. If there are no deep blocks the lengths are bounded.
This proves the observation for each \(c\), with no uniform eventual
growth constant needed.

The contradiction below needs a lower bound for an infinite orbit
of a single operator. Suppose \(u_{j+1}=Y u_j+e_j\), where \(Y\)
is linear and the errors lie in a fixed
finite-dimensional space. The span through \(j=N\) is either bounded
for all \(N\) or has dimension at least \(N-O(1)\). The \(K[y]\)-module
generated by the initial vector and an error basis, with \(y\) acting
by \(Y\), is a sum of a finite-dimensional torsion part and a finite
free part. Once the maximum polynomial degree on the free part exceeds
the largest degree of an error component, it increases by one at
every step, giving independent vectors. Otherwise the degrees stay
bounded. No bound on scalar coefficients of the errors is involved.

\subsection{The cost of suppressing restarts}

\begin{lemma}\label{lem:block}
Suppose
\begin{equation}\label{eq:trajectory}
m_{va}=\Phi_a m_v+\xi_{v,a}
\end{equation}
with errors in a fixed finite-dimensional space of pairs. If
\(\mathcal F(m_{vQ^j})\) has finite span separately for all \(v,Q\),
then the \(C_v=\pi m_v\) have finite span modulo \(S_0\).
\end{lemma}

In particular the lemma applies to the orbit of an initial zero
relation with all \(\xi_{v,a}=0\).
\begin{proof}
Fix \(v,Q\) and abbreviate \(m_{vQ^j}\) to \(m_j\). A scalar
block already has finite span. For a general block, one step propagates
the error space in \eqref{eq:trajectory} and the finite restart images
in \eqref{eq:update} through only finitely many parts of the monomials
of \(Q\). The resulting error space is independent of \(j\).
If the images of \(C_j\) in \(E^d/S_0\) have infinite span, the
single-operator argument for \(A[Q]\) gives dimension at least
\(N-O(1)\) through \(N\). On combinations of \(m_0,\ldots,m_N\)
we impose
\begin{equation}\label{eq:constraints}
\mathcal F(m)=0,\qquad t(\Phi_w m)=0
                                      \quad (|w|\le n).
\end{equation}
The first has bounded codimension by hypothesis. The second costs
only \(O(n+1)\) conditions \emph{independently of \(N\)}. Indeed
\(m_{j+1}=\Phi_Q m_j+\eta_j\), with a fixed finite list spanning the
\(\eta_j\). All \(m_j\) are combinations of powers \(\Phi_Q^b\)
on that list and \(m_0\). On the direct sum of these finitely
many sequences the rows \(t\Phi_w\), as functions of \(b\), have
generating functions of the form \eqref{eq:cost} with \(p=e\)
by \eqref{eq:responses}. Their joint rank is \(O(n+1)\).
Restricting to the \(m_j\) cannot increase it.

Let \(N=\lceil L(n+1)\rceil\) with \(L\) fixed large enough that
the projected rank exceeds this codimension for large \(n\).
Some combination satisfies \eqref{eq:constraints} with
\(c=\pi m\notin S_0\). We now apply the exact maps \(\Phi_w\),
introducing no further errors. Every prefix has zero restart, so
\(\pi\Phi_w m=A[w]c\) for \(|w|\le n\). These states remain in
\(\mathcal K\) and are reachable from the fixed initial and error
list within length \(|v|+N\deg Q+n\). Lemma~\ref{lem:leading}
therefore gives \eqref{eq:gap} with a constant independent of \(n\).
The uniform gap contradicts \(c\notin S_0\) for large \(n\), even
though \(c\) may vary with \(n\). Thus each projected block has
finite span. In the quotient coordinates above the word-column
lemma applies to \eqref{eq:update} and \eqref{eq:trajectory},
giving joint finite span.
\end{proof}

\section{Linear growth and almost invariant subspaces}\label{sec:module}

The columns of zero relations form a subspace preserved by the
letter matrices up to the finite-dimensional restart terms. We need
a finite set of polynomial blocks that detects growth modulo any
such subspace. The same list must work as we enlarge the subspace
by successive families of derivatives in Section~\ref{sec:cert}.

For a left module
\(M\) over an algebra with generators \(A_a\), call a subspace \(J\)
\emph{almost invariant} if \(A_a J\subset J+F\) for one finite-dimensional
\(K\)-space \(F\) and every generator. Sums and intersections of
finitely many such spaces are almost invariant. For intersections use
that the intersection of two finite-dimensional enlargements enlarges
the intersection by only finitely many dimensions, by the map to the
two quotients. Almost invariance passes to images under module maps
and holds for any fixed algebra element.

\begin{lemma}[A finite list of polynomial blocks]\label{lem:module}
Let \(\mathcal A\) be a unital \(K\)-algebra of matrices over a
division ring with central \(K\). Suppose a finite set of generators
\(A_a\) satisfies
\(\dim\langle A[w]:|w|\le n\rangle=O(n+1)\). There is a finite list of free
polynomials \(Q\) depending only on this algebra and its generators
such that the following holds in every left module \(M\). Let \(J\)
be almost invariant and
\[
                    u_{va}=A_a u_v+e_{v,a}
\]
with finite-dimensional errors. If for each word \(v\) and each \(Q\) on the list
the family \(\{u_{vQ^j}:j\ge0\}\) has finite span modulo \(J\), then so does the whole family \(u_v\).
\end{lemma}

\begin{proof}
\emph{Choosing the polynomials.} A composition flag for the action
on the finite-dimensional right vector space over the division ring
will reduce each infinite diagonal image to one central variable.
We use the theorem of Small and Warfield~\cite[p.~386]{sw} that a
prime affine algebra of Gelfand--Kirillov dimension one over a field
is finite as a module over its center.
Each diagonal image is prime. Given nonzero operators
\(X,Y\) there, the translates of a nonzero image vector of \(Y\)
span the irreducible space over the division ring, so \(X A Y\ne0\)
for some algebra element \(A\). The length filtration in each image
has at most linear growth. If the image is infinite dimensional,
that filtration grows strictly at each step and hence has
Gelfand--Kirillov dimension one. Small and Warfield's theorem applies.

For such an image \(A\) with center \(Z\), let \(b_j\) generate
\(A\) as a \(Z\)-module. The expressions of \(1\), the algebra
generators and the products \(b_jb_k\) in these generators involve
only finitely many central coefficients. Let \(Z'\) be the
commutative \(K\)-algebra they generate. The
\(Z'\)-span of the \(b_j\) is a subalgebra containing the generators,
so it equals \(A\). As \(Z'\) is Noetherian, its submodule \(Z\)
in \(A\) is finite over it. Primeness makes \(Z\) a domain.
Two algebraically independent central elements would give quadratic
growth already in their monomials, and transcendence degree zero
would make \(A\) finite dimensional. Thus \(Z\) has transcendence
degree one. Noether normalization makes the image
finite over \(K[y]\) for a central element of that image. For each
such \(y\) we choose a free polynomial \(Q\) whose \(A[Q]\) lifts it,
using the reversed word convention. The lift need only be central
in the diagonal image. This fixes the list before any choice of
module or almost invariant subspace.

An ordered product of the diagonal kernels has zero diagonal.
Its flag-length power vanishes. The order of successive quotients
below is the order in which the kernel factors act on the left.

\emph{Passing to one diagonal quotient.}
We restrict to the submodule generated by the initial vector and
the finite error list, intersecting \(J\) with it. Bars denote
images in the quotient by the first kernel times this module.
For a finite-dimensional image algebra this quotient module
is finite dimensional. Otherwise it is finite over \(K[y]\).
The space \(\bar J\) is almost invariant under \(y\).
Let \(P\) project onto a complement along \(\bar J\).
The complement is finitely generated under the compression \(Y=P y\)
to it. Generators are the projections of finitely many \(K[y]\)-generators
together with a basis of the finite-dimensional space
\(P y\bar J\). Induction on powers
of \(y\) proves the assertion. On this complement
\[
                   P\bar u_{vQ}=Y P\bar u_v+\eta_v .
\]
The error \(\eta_v\) is in a single finite-dimensional space for all \(v\),
also on polynomial indices. By the free and torsion decomposition
over \(K[y]\), any projected state above the fixed degree bound
would force infinite span along its \(Q\)-block. Thus all projected
states have finite span modulo \(\bar J\).

\emph{Correcting the remainders.}
Subtracting from \(u_v\) a lift of that finite span and an element
of \(J\) leaves a remainder in the first kernel times the module.
Its errors belong to \(J\) plus a finite space by almost
invariance. More precisely one must remove the possibly varying
\(J\)-part of those errors to iterate in the next module. The following
choice of projections gives this step explicitly.

Write \(M_1\) for the new module, \(J_1=J\cap M_1\) and \(r_v\)
for the remainders. Their errors in \(M_1\) split as
\(j_{v,a}+f_{v,a}\) with \(j_{v,a}\in J_1\) and the \(f\)'s in
a fixed finite-dimensional subspace of \(M_1\), by projecting
\((J+F)\cap M_1\) modulo \(J_1\). For a linear projection \(L\)
of \(M_1\) onto \(J_1\), define \(s_e=0\) and
\[
             s_{va}=j_{v,a}+L A_a s_v.
\]
Then \(r_v-s_v\) has errors \(f_{v,a}+(1-L)A_a s_v\) in a fixed
finite space by almost invariance. Its block hypothesis modulo
\(J_1\) is retained since \(M_1/J_1\) injects into \(M/J\) and
the corrections lie in \(J\) plus a fixed finite space. At the next
step we again take the submodule generated by the new initial element
and errors. The zero product of kernels ends the induction, also
when the polynomial list is empty. Each step changes the family
only by elements of \(J\) and a fixed finite-dimensional space, so
the conclusion lifts through the flag.
\end{proof}

\subsection{The bounded-error property at the new level}\label{sec:completebe}

For \eqref{eq:be} in \(G\) we lift the initial member and a fixed
error basis together by \eqref{eq:tail}--\eqref{eq:update}. The given
scalar coefficients of the errors then yield \eqref{eq:trajectory}
with \(\mathcal F(m_v)=f_v\). Write \(P_*=\pi\mathcal K\), almost
invariant under the \(A_a\) by \eqref{eq:update}. Since any two
pairs with the same output differ by a kernel element, the map to
\(C\bmod P_*\) factors through the output. Each polynomial block
therefore has finite span modulo \(P_*\).

By Lemma~\ref{lem:block} the columns have finite span modulo \(S_0\).
Subtracting lifts of a basis puts them in \(S_0\) with errors still
in a fixed finite space. The block hypothesis passes to the corrected
columns modulo \(P_*\cap S_0\), since this quotient of \(S_0\)
embeds into the quotient by \(P_*\). Lemma~\ref{lem:module} on
\(S_0\) gives finite span modulo \(P_*\) for the original columns.

Subtracting suitable elements of \(\mathcal K\) from \(m_v\) puts
the new columns in a finite span without changing \(f_v\). The errors of
these pairs differ from the original errors by elements of
\(\mathcal K\) with columns of finite span, by \eqref{eq:update}. The full differences
therefore have finite span by injectivity of \(\pi\) on \(\mathcal K\).
Now the new \(L_v\) satisfy \eqref{eq:be} with a finite list of errors in \(E\),
again by \eqref{eq:update}. Their polynomial blocks have finite span because the
columns have finite span and \(L\mapsto L T\) is injective. \beprop{} for
\(E\) proves finite span for all \(L_v\), hence for all \(f_v\).
Reflection proves the other orientation. This induction used only
\beprop{} at the preceding level.

\section{Finite certificates for zero}\label{sec:cert}

A zero output may have an infinite-dimensional invariant span of
derivative pairs. We need a finite description of that span. For a
single test row in \eqref{eq:tail}--\eqref{eq:update} let
\(m_v=\Phi_v m_e\). If \(F=\mathcal F(m_e)=0\), every pair lies
in \(\mathcal K\). Injectivity of \(\pi\) there lifts relations on
the \(C_v\) to full pairs. We construct a spanning list from finitely
many polynomial blocks, each with one repetition parameter.

\subsection{A spanning family with one repetition parameter}\label{sec:span}

By Lemma~\ref{lem:block} write \(C_v=u_v+l_v\) by a fixed scalar-linear splitting
on their span, with \(u_v\in S_0\) and \(l_v\) in a fixed finite space.
The \(u_v\) have finite-dimensional errors under \(A_a\), and their
span through length \(n\) has dimension \(O(n+1)\) by Lemma~\ref{lem:leading}.
The algebra \(\mathcal A\) acts on \(S_0\) as in
Lemma~\ref{lem:module}. The splitting and the
following constructions are for existence only.
For a fixed word \(p\) and polynomial \(Q\) from Lemma~\ref{lem:module} consider
\begin{equation}\label{eq:group}
u_{pQ^j r},\qquad j\ge0,
\end{equation}
with finitely many word continuations \(r\), initially \(e\).
For \(Y=A[Q]\) we make \(\mathcal A\) a \(K[y]\)-module by
multiplication by \(Y\) on the \emph{right}. Its localization over
\(K(y)\) has finite dimension. Indeed, suppose \(b'\) localized
word images of maximum length \(b\) are independent. Their multiples
by \(1,Y,\ldots,Y^N\) are \(b'(N+1)\) independent vectors through
length \(b+N\deg Q\). Dividing the linear growth bound by \(N+1\)
and letting \(N\) grow bounds \(b'\) independently of \(b\).
No finite generation over \(K[y]\) is required. We retain \(e\)
and add continuations whose images give a localized basis.
For each \(r,a\) there are polynomials \(d\ne0,t_{r'}\) with
\begin{equation}\label{eq:denom}
A[ra]d(Y)=\sum_{r'} A[r']t_{r'}(Y)
\end{equation}
on \(S_0\). Clearing the denominators leaves a torsion element,
annihilated by one more nonzero polynomial depending on the relation.
If the localization vanishes, the right side can be zero.

For \(u\) the analogue of \eqref{eq:denom} on sequences, with \(y\) acting by
forward shift of \(j\), holds up to a sequence of finite-dimensional
span. Indeed for fixed \(k,r\),
\(u_{pQ^{j+k}r}-A[r]Y^k u_{pQ^j}\) lies in a fixed finite space,
by finitely many error updates, independent of \(j\). Thus
\begin{equation}\label{eq:shifts}
\sum_k d_k u_{pQ^{j+k}ra}
          -\sum_{r',k} t_{r',k} u_{pQ^{j+k}r'}
\end{equation}
has finite span. The leading coefficient of \(d\) expresses each
successive appended state in terms of earlier ones and listed states,
up to this finite-dimensional space. Only finitely many initial
exceptions remain. Since appending \(a\) differs from applying
\(A_a\) by a bounded error, the span of \eqref{eq:group} is almost
invariant.

\paragraph{Why finitely many groups suffice.}
Let \(J\) be the span of the groups chosen so far, initially zero.
If the \(u_v\) have infinite span modulo \(J\), Lemma~\ref{lem:module}
gives \(p,Q\) with infinite span of \(u_{pQ^j}\) modulo \(J\).
We adjoin this group with its continuations. To see why the process
stops, consider a projection onto a complement of \(J\). The sequence for
\(p,Q\) has update by the compressed \(Y\) with finite-dimensional
errors since \(J\) is almost invariant. By the single-operator argument in Section~\ref{sec:gap}
it adds at least \(N-O(1)\) dimensions through \(j=N\) modulo all
earlier groups. For any finite number \(b\) of additions, their
combined dimension is therefore at least \(bN-O_b(1)\). All these
vectors use lengths at most \(c_b+N D_*\), with \(D_*\) the maximum
of 1 and the degrees in the \emph{fixed finite list} of Lemma~\ref{lem:module}.
This contradicts the common linear growth bound for large \(b\)
and then large \(N\). If that list is empty Lemma~\ref{lem:module} already gives
finite span.

The \(l_v\) have finite span, so replacing the \(u_v\) by the
\(C_v\) leaves only a finite-dimensional quotient to span. Finitely
many additional word indices, including \(e\), suffice.
The differences \eqref{eq:shifts} for \(C\) still have finite span.
Injectivity of \(\pi\) on \(\mathcal K\) lifts both the spanning
property and the finite-dimensional defect spaces to full pairs.

\subsection{Computing the generating function of a pair}\label{sec:weighted}

For \(m_{pQ^j r}\), or an individual word case, we can compute the
generating function of the \emph{full pair} in \(E\) over \(K(s)\).
We detail this even for a guessed presentation on which independence
has not been checked.

Here \(\lambda(v)=l M_v\rho\) comes from a probe of
Section~\ref{sec:basic}. The endpoint vectors are rational and regular
at zero, and the constant edges are acyclic. Thus only finitely many
words contribute at each order of \(s\).
For any \(f\) put \(D_\lambda f=\sum_v\lambda(v)D_v f\).
For a product,
\begin{equation}\label{eq:prod}
D_\lambda(fg)=(D_\lambda f)g+
       \sum_b (l r_f)_b \sum_{w\ne e}(M_w\rho)_b D_w g.
\end{equation}
In the first term the erased prefix ends in \(f\), possibly
at its very end. In the second it extends by a nonempty word into
\(g\). Weighted quotients preserve every \(E_j\) over \(K(s)\).
For a regular input this is a finite path sum. For a layer \eqref{eq:affine},
now allowing \(A_a\) in the lower class, put
\(Z_b=\sum_v(M_v\rho)_bD_v h\). Splitting the first letter gives
\[
 Z_b=\rho_b h+
       \sum_{a,c}(M_a)_{bc}\big(Z_c A_a+G_{ca}\big).
\]
Here \(G_{ca}\) is the sum of the weighted quotient of \(b_a\) and
the second term of \eqref{eq:prod} for \(hA_a\), with \(l\) selecting
row \(c\). Both are lower. In the second term \(h\) contributes only
its scalar matrix evaluation \(r_h\), computed by a finite linear
system over \(K(s)\). Right matrix inversion over the lower class
now gives the \(Z_b\), since at the empty word and \(s=0\) the
transfer is nilpotent by triangularity. Unfolding the terms that
retain \(h\) gives \(A_{a_\ell}\cdots A_{a_1}\) for the erased
word \(a_1\cdots a_\ell\). Hence \eqref{eq:prod} gives
\[
 D_\lambda(hC+L)
       =h\Big(\sum_v\lambda(v)A[v]\Big)C+L_\lambda ,
\]
where \(L_\lambda\) is a computable lower row. General products
follow from \eqref{eq:prod}. For a unit inverse, the bridge formula
of Section~\ref{sec:basic} uses the two diagonal inverses, which
exist by the unit condition, and the already computed mixed block
of \(f\). A bridge array is obtained
by the same weighted quotient with one specified adjacent erased
letter. All calculations are valid in the power expansion at \(s=0\).

The scalar restart weights in \eqref{eq:update} come from the full
response row \eqref{eq:responses}. Grouping terms by their last
restart gives the row at \(v\) as
\[
           D_v q+\sum_{v=p a w} t(\Phi_p m_e) D_w(D_a P).
\]
For the weighted sum the scalar prefix weights are obtained by evaluating
\eqref{eq:responses} at \(M\), followed by \(M_a\). The preceding
calculation applies to \(q\) and to the fixed decompositions of
the rows of \(D_aP\), even if the presentation is dependent.
Indeed, in the absence of restarts a single step on
\(hC+L\) gives the formal pair
\((A_aC,D_aL+h(e)D_aC+b_aC)\). Iteration gives leading term \(A[v]C\).
In \eqref{eq:prod} every term crossing into \(C\) goes to the lower
part, precisely as in this one-step formula. With a last restart
\(pa\) in the displayed sum, the same calculation on each
prescribed row of \(D_aP\) gives both coordinates for the
remaining suffix \(w\). Thus the weighted computation implements
\eqref{eq:update} term by term. This also
proves rationality in \(s\) of each fixed word coefficient of the
weighted pairs by word recursion. The coefficients are regular at
zero since the probe expansion uses only nonnegative powers of \(s\).
A fixed shift \(j\mapsto j+k\) replaces the initial path by the
finite polynomial \(p Q^k\).

\subsection{Checking a proposed certificate}\label{sec:check}

The verifier checks three parts of a certificate. Its scalar data
lie in \(K\), except for the generating functions in the third part.
\begin{enumerate}
\item The certificate lists finitely many families \(m_{pQ^j r}\),
  grouped by \(p,Q\), and individual words including \(e\).
  The verifier checks \(\mathcal F(m)(e)=0\) on the whole list
  using the weighted empty values and \eqref{eq:tail}.
\item For each individual word and letter the certificate expresses
  the \(\Phi_a\) image in finitely many specified members of the list.
  For each group, continuation and letter it supplies the polynomials
  \(d,t_{r'}\) of \eqref{eq:shifts}. The verifier checks \(d\ne0\)
  and the individual identities, together with the expansions of
  \(m_{pQ^j ra}\) for \(0\le j<\deg d\).
  This range is empty for constant \(d\).
\item With \(m\) in place of \(u\), the certificate expresses
  \eqref{eq:shifts} as \(\sum_\nu\gamma_{\nu,j}\,m_{w_\nu}\)
  for specified listed members. It gives each generating function
  \(\sum_{j\ge0}s^j\gamma_{\nu,j}\) as a rational function.
  The verifier checks regularity at zero and applies the lower
  zero test to the generating identities in \emph{both} components
  of the pairs, as it does for the finite expansions.
\end{enumerate}

For soundness, expansion at zero gives every coefficient identity.
The nonzero leading coefficient of \(d\) expresses the next appended
pair in terms of earlier appended pairs and listed members. The second
check supplies the initial cases. Thus the span is invariant under every
\(\Phi_a\), contains \(m_e\) and has zero empty output. By
\eqref{eq:update}, \(F(v)=0\) for every word \(v\).

For completeness, suppose \(F=0\). The spanning families of
Section~\ref{sec:span} meet the first two conditions. For the third,
choose a basis of the finite-dimensional span of the differences
in \eqref{eq:shifts} for pairs. Each basis vector is a finite
combination of listed members. From the union of their supports we
select an independent sublist spanning a possibly larger space.
A nonsingular minor of finitely many word-entry evaluations recovers
the scalar coordinates in this sublist. Their generating functions
are rational by Section~\ref{sec:weighted} and regular at zero.

\subsection{Termination of the decision procedure}\label{sec:algorithm}

For \eqref{eq:tail} a proposal specifies retained slots including
slot zero and a substitution \(T=\mathsf{S}T'\) over \(E\), identical on the
retained slots. The corresponding rows of
\(\mathsf{S}T'=\epsilon+P\mathsf{S}T'\)
define \(T'\). They are proper because \(P(e)=0\). The verifier
checks the omitted rows of \(\mathsf{S}T'-\epsilon-P\mathsf{S}T'\) and the target
on this same retained system by Section~\ref{sec:check}. Slot
zero represents the constant term, so the test rows lie in \(H E\).
Uniqueness of the original solution then proves the substitution
sound. Repeated shortest-word elimination supplies a choice with
independent retained tails in the zero case.

The pair calculations use \eqref{eq:affine}, regular multipliers
and the product rule. Any further reduction of \(h^0\) includes
explicit substitutions over \(E\). The affine tests of
Section~\ref{sec:errors} verify these identities separately, including
the empty values and any omitted derivative equations on the retained
subrow. The verifier uses the identities alone. It need not establish
minimality, independence, a growth constant or a division-ring identity.

The algorithm enumerates finite proposals and certificates fairly,
rejecting malformed data and invalid pivots. Each verification
terminates by the zero test one level lower, also over \(K(s)\).
In parallel it enumerates words,
computing their coefficients by the defining length recursions.
A nonzero comparison has a witness, and a zero one has an accepted
proposal. This proves Theorem~\ref{thm:series} by induction from the regular
case. The search uses only the enumerable coefficient field and
effective scalar rational function extensions. It does not need to find the changes of center, almost
invariant spaces or dimension bounds from the existence proof.

\section{Height reversals and linear layers}\label{sec:machines}

The invariant in the reduction for Theorem~\ref{thm:main} is the
sequence of choice identifiers, including the two endpoints.
We sum weights only after establishing the path correspondence.
For example, a silent self-loop of weight zero that leaves a
successful configuration unchanged can be repeated arbitrarily
often on the same input.

\subsection{The machine and its final growing phase}

A one-way machine has finite control, a finite stack alphabet and
an initially empty stack. A transition reads a letter or \(e\),
can inspect the top or emptiness, and pushes one symbol, pops one
symbol or stays at the same height. A stay may rewrite a nonempty
top. A pop at empty is disabled. A replacement by several symbols
splits into a rewrite and monotone unit pushes. The private states
allow only the prescribed continuation and no final choice. The
original label and weight occur once, and each positive jump
becomes a nonempty run of pushes, preserving the reversal and
peak counts. A final test may inspect the state, top or
emptiness. Parallel choices remain distinct. We retain zero-weight
choices both in counting successful runs and in the bijection.

Finite control stores the last nonzero sign and the reversal count
and rejects a move exceeding the bound. The first nonzero sign is
positive. Control also caches the top, with a special indicator for
emptiness. A physical push saves the old top \(g\) and installs the
new one. A pop restores \(g\). A rewrite changes only the cache.

\begin{proposition}\label{prop:peaks}
For \(k>0\) there is an effective weight-preserving bijection from
successful paths to successful balanced paths of a new machine with
at most \(p=\lceil k/2\rceil\) peaks. Bound zero gives exactly regular
series.
\end{proposition}

\begin{proof}
For \(k=2p-1\), a successful final choice initiates a private drain
of forced silent pops of weight one. The choice carries its original
weight exactly once. A path ending in growth had at most \(2p-2\)
reversals and gains at most one. A path ending in descent gains none.
An empty stack needs no drain moves.

For \(k=2p\), precisely the push causing reversal \(2p\) starts a
simulation in finite control. This push tests the old cache and
installs the new top in a separate register. The guard forbids every
later pop. Thus the simulated stack stays nonempty, and its top
suffices for every subsequent push, rewrite and final test.
The last physical change was a pop. The same drain follows the
final choice, possibly on an empty physical stack. Paths that never
switch already meet the odd bound. Removing the private drain and
reading the recorded identifiers recovers the unique original path,
including which push, if any, started the simulation.

After stays are deleted a nonflat balanced history starts positive
and ends negative. With \(j\) peaks it has \(2j-1\) reversals.
Flat histories have no peaks. When \(k=0\) a first pop would already
be a reversal, so the cache alone gives a finite automaton. Trimming
to successful paths leaves an acyclic graph of silent edges by
finite success. Summing its paths before each letter and before the
final choice gives a finite representation, including the value at
\(e\). Conversely every such representation uses stays alone.
\end{proof}

For example, take \(k=2\) and the history \(++-++\), ignoring stays.
The fourth move begins the last growing phase. The physical stack
has height one after \(++-\) and stays there until the final test,
although the simulated stack finishes at height three. The drain adds
one pop, giving \(++--\) with a single peak. Processing both final
pushes physically would have created an extra peak on draining.

\subsection{First returns counted by peaks}

A balanced segment returns to its starting height without dipping
below it. Its endpoint states include the cache and the guard.
Let \(J,U_g,V_g\) describe stays, pushes saving \(g\) and pops
restoring \(g\), respectively. Before adding the polynomial entries
we keep the individual choices as grammar alternatives, with silent
labels contributing to \(e\). We first interpret the following
matrices as grammar variables. The entries of \(B_i\) describe balanced paths
with \(i\) peaks, those of \(P_i\) a single primitive (a push, a
balanced interior and its matching pop), and those of \(T_i\) such a
primitive followed only by stays. For \(p\ge1\) the rules are
\begin{equation}\label{eq:machine}
\begin{aligned}
 B_0&=I+J B_0,\\
 P_1&=\sum_g U_g(B_0+B_1)V_g,\\
 P_i&=\sum_g U_g B_i V_g &&(2\le i\le p),\\
 T_i&=P_i+T_i J &&(1\le i\le p),\\
 B_i&=J B_i+T_i+\sum_{j=1}^{i-1}P_j B_{i-j} &&(1\le i\le p).
\end{aligned}
\end{equation}
Removing a leading stay or taking the first matched return partitions
the paths. A wrap creates one peak if its interior is flat and otherwise
retains the interior peak count. After the return, the suffix belongs
to \(B_{i-j}\) if it has a peak. For a flat suffix the rule for
\(T_i\) removes trailing stays from the right, one at a time.
The decomposition is unique for each sequence of choices. Silent
moves can give distinct paths with the same word cut.

The roots are the endpoint choices attached to
\(\sum_{i=0}^p B_i\). Some unused entries could have infinitely many
silent derivations. We compute productivity of individual variables
and then reachability through productive rules from the roots, using
existence of derivations independently of their weights. Each surviving
variable has both a fixed successful context and a terminating
derivation. A same-level cycle with empty word contexts could be
iterated there. The steps \(B_i\to T_i\to P_i\) alone cannot cycle,
so each traversal adds a stay or a matched pair of choice identifiers.
This contradicts finite success on a single word. The same argument
excludes useful silent cycles at level zero. Summing the acyclic unit
paths preserves multiplicities in every characteristic. If no root
survives, the series is zero.

Level zero is regular. At level one the flat interior contributes a
regular forcing. At any positive level \(i\), \(B_i,P_i,T_i\) thus
form a single linear layer with forcing in \(E_{i-1}\), since both
positive indices in a split are strictly smaller. For example, the terms
\(P_3B_1,P_2B_2,P_1B_3\) at level four can all be summed in \(E_3\)
before wrapping. This argument works for every split at every level
and does not require recognizing the split in the input. Thus the
output has an \(E_p\)-presentation. In the disjoint union we negate
the second machine's initial weights. The result represents the
difference, also in characteristic two. Theorem~\ref{thm:series}
decides its vanishing, proving Theorem~\ref{thm:main}.

For \(p=2\) the only nonlinear forcing is \(P_1B_1\). Enclosing
both factors in a matched pair need not preserve a factorization.
In the affine tests of Section~\ref{sec:errors}, the variable
coefficients at this layer are regular, so only regular pivots are
inverted. Fixed quotients split a product at a cut, and regular
outer multipliers can be absorbed into the adjacent linear factor.
Thus the inhomogeneous terms throughout elimination are sums
of linear series and products of two linear series. This gives
the finite reduction claimed for three and four reversals.

\section{Scope and open boundary}\label{sec:scope}

Every series in the hierarchy has a rational length generating
function \(\sum_w f(w)s^{|w|}\). The alphabet is finite, so sending
each letter to \(s\) defines a homomorphism. Each layer becomes a
finite linear system over \(K(s)\)
invertible at \(s=0\), and all the closure operations preserve
rationality. This gives a concrete obstruction to extending the
argument by adding more finite levels.

Consider the unambiguous grammar \(S\to e\mid aSbS\), with unit
weights. The first return to balance fixes the split, yet the two
children can both call the current recursive level. Its length series
satisfies
\[
                         f=1+s^2 f^2 .
\]
If \(f=p/q\) in lowest terms with \(q(0)\ne0\), then
\(pq=q^2+s^2p^2\), so coprimality gives \(q\mid s^2\), whence
\(q\) is constant. But \(f(0)=1\) and \(2+2\deg f>\deg f\)
rule out a polynomial in every characteristic. Thus this series lies outside
the union of the levels. This obstruction concerns the presentation
method. It gives no undecidability result.

The present proof does not settle equivalence for unrestricted
field-weighted context-free grammars or language equivalence for
unrestricted unambiguous context-free grammars. In particular it
gives no unrestricted weighted analogue of the deterministic result
of S\'enizergues~\cite{sen}. It also leaves aside machines with
infinitely many successful runs on a word. We obtain no explicit
bound on distinguishing word lengths or certificate sizes.

\section{Examples and scope of the computations}\label{sec:checks}

The accompanying program checks individual identities and compares
finite coefficient tables. Its symbolic calculations use regular
representations over \(\bbF_p(s)\) for \(p=2,5,101\). In those
calculations, equality of regular series is decided exactly by
reachable row spaces. The general separation, growth and termination
arguments are proved in the paper. The program does not search for
certificates on arbitrary inputs.

\subsection{A certificate that returns to the same factor}

For the series \(P,Q\) from the introduction, with \(W=b\), we
specify \(Z\) independently by the linear equation
\[
               Z(1-a)=aZ+P-aP+Q(1-a)-1.
\]
The tail column is \(T=(1,Y,F)^{\mathsf t}\) with \(Y=Q-1\) and
\[
                  F=P-Z+Q-1+(P-1)Y+(P-1)F .
\]
The relation \(Z=PQ\) implies \(F=0\) by properness of \(P-1\).
The last term can restart the same tail arbitrarily often. Checking
both components of the pair makes the contribution of this restart
visible even when the output vanishes.

With \(h=(P,Q,Z)\), let \(m\) have zero leading matrix and lower
row \((0,0,1)\). Put \(m_0=\Phi_a m\), \(U=(1-a-s)^{-1}\) and
\(V=(1-sb)^{-1}\). Define the pair \(f\) with zero lower row by
the following expression for \(hC\), taking the displayed right
multipliers as its coordinates,
\[
              \big(PV(b-(b-1)U)-ZU,\ PbV,\ PbV\big).
\]
For \(g=\Phi_b f\) the identities are
\[
 \Phi_b m=0,\qquad f=m_0+s\Phi_a f,\qquad
 \Phi_a g=m_0,\qquad \Phi_b g=s g
\]
in both components, with zero empty output for \(m,f,g\).
Indeed, multiplying the equation for \(Q\) on the left by \(1-b\)
clears the regular factor \(D\). The defining equations now give \(D_aP=Pb\), \(D_bP=D_aQ=0\),
\(D_bZ=D_bQ=Q(1-a)-1\) and
\(D_aZ=(Z+P(b-1))(1-a)^{-1}\). Substituting these in
\eqref{eq:update} and using \(V=1+sbV\) and \((1-a-s)U=1\)
gives the four equalities. The program checks them over each of
the three indicated fields.
The coefficients of \(s^j\) in \(f,g\) correspond respectively to
\(a^{j+1}\) and \(a^{j+1}b\). These equations close the indicated
span under both letters. The last entry of the row represented by
\(g\) has empty coefficient one. Omitting the restart changes both
of its derivative identities.

A separate test uses \((1-(P-1))^{-1}\) and the block \(a+b\).
For \(W=b\) and \(W=b^2\) the program checks rational formulas
for both coordinates of the combined block update. At width one
it solves the restart constraints
of \eqref{eq:constraints} involving \(t\), using powers through
\(19\) and continuations through length five. In each field the
rank is six. A surviving nonzero column agrees with the pure matrix
updates on the \(63\) continuations. This test concerns suppression
of restarts alone and does not assume zero output.

\subsection{Finite comparisons}

For a family of mixed splits take \(W=b\) or \(b^2\), with the
corresponding \(D,P,Q\) of the introduction. Define
\[
 \begin{aligned}
 H_i&=T_i+aH_iW, & G_j&=S_j+DG_j a, \\
 T_1&=1, & S_1&=1,\\
 T_i&=bH_{i-1}P\quad(i>1), & S_j&=QG_{j-1}b\quad(j>1).
 \end{aligned}
\]
Here the letters \(H_i,G_j\) denote individual series. Expanding
\((H_i-T_i)(G_j-S_j)\) and using \(WD=W+D\) yields a second
recursion for \(J=H_iG_j\),
\[
        J=aJ+Ja+H_i S_j-aH_iS_j+T_iG_j-T_iG_j a-T_iS_j .
\]
For \(2\le i+j\le7\), the direct cut sums and this recursion agree
on all binary words through length ten, with one additional check
per split and width at \(ab^{i+j-2+2|W|}a\). The \(86{,}016\)
comparisons include this last test even when its word is already in
the enumeration. Summing the paired results checks only consistency.

For \(i=2,j=1\) write \(T=T_2=bPP\). The forcing term
\(TQ-TQa-T\) has \(b\)-derivative \(PP[Q(1-a)-1]\).
The letter system compares the bracket with \(DQa(1-a)-a\),
forming \(DQ\) by left multiplication. It detects omission of
\(-TQa\). The integer calculation
retains \(PP\) and checks the derivative against \(PZ(1-a)-PP\)
through length nine, using the separate recursion for \(Z\).

The program also compares \eqref{eq:shift} with a subword calculation
using two noncommuting center matrices and a three-peak series
truncated at length eight (\(511\cdot31=15{,}841\) matrix
comparisons). On the \(1{,}023\) binary words through
length nine in Section~\ref{sec:gaps}, suppressing the internal splits
\((2,0),(1,1),(0,2)\) individually changes \(0\), \(134\) and \(44\) integer
coefficients, respectively, with both exterior rules retained.
Direct paths and a first-return recursion agree on \(91\) tables
(thirteen lengths and seven peak counts, including empty tables)
for a layered acyclic machine with signed weights, silent labels
and two saved colors. The drain check covers sign histories and
bounds through twelve,
counting the placements of stays by binomial coefficients. An independent
traversal keeps the stays in place. Both methods count
\(2{,}144{,}299\) admissible history and bound pairs.

For the polynomial weights the program compares the reversed finite
representation with direct powers of \(c+ca+ab-ba\) for \(c=1,2\).
It uses prefix \(abb\), powers zero through five and the \(511\)
binary words through length eight.
At \(p=2\), choosing \(c=1\) retains the empty block and both positive
block lengths. The cyclic test compares twelve powers of \(ab-ba\)
at the three phases of a period-three specialization. A separate
matrix-unit example checks \(u^2=v^2=0\) and \(uvu=u\). Thus the
product \(uv\) need not be nilpotent even when both generators are.
This explains the use of the entire proper ideal in
Appendix~\ref{app:nilpotent}. The finite test ranges impose no cutoff
on either decision theorem.

\begin{samepage}

\section*{Formalization}
The accompanying Lean~4 archive
\begin{center}\small\texttt{weighted-pushdown-automata-bounded-height-reversals-lean4-v112.tar.gz}\end{center}
formalizes the ten numbered results of this manuscript (Theorems~\ref{thm:main} and~\ref{thm:series}, Lemmas~\ref{lem:intersection}--\ref{lem:module}, and Proposition~\ref{prop:peaks}) in Lean~4.35.0 against Mathlib, checked independently by Lean's kernel checker, \texttt{leanchecker-paranoid}, and \texttt{nanoda\_bin} under the standard foundational axioms (\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}). In Theorem~\ref{thm:main}, automata are encoded over finite input alphabets, control states, stack symbols, and choice identifiers via the total Boolean decision procedure \texttt{WPDA.Stack.equivalent}. In Lemma~\ref{lem:family}, \texttt{WPDA.Direct.indexed\_algebra} works directly with matrix representatives for fractions, while the division-ring formulation \texttt{WPDA.Direct.indexed\_division} is proved conditionally under the explicit single-expression representation interface \texttt{Direct.MatrixModel} rather than constructing an abstract skew field of fractions inside Lean. Unnumbered remarks and computational examples remain outside the formalization, and no Lean proof depends on \texttt{verify.py}.

\section*{Author contributions and use of AI}
Qian Peng and Peiwei Wu conceived the research program, formulated the algorithmic framework and proof strategy, reviewed and revised the manuscript and the Lean 4 formalization scope, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, Lean 4 formalization, verification scripting, and manuscript drafting.

\end{samepage}

\clearpage
\appendix
\section{The word-column lemma}\label{app:word}

We prove the word-column lemma of Section~\ref{sec:errors}.
In the recursion
\[
        c_{va}=A_a c_v+d_{v,a},\qquad c_v\in S^m,
\]
the errors range over a fixed finite-dimensional \(K\)-space. Each
entry of the matrices, the initial column and an error basis evaluates
rationally at \(sN\) for every constant matrix tuple \(N\) over \(K\).
Assume finite \(K\)-span separately on every family \(c_{vQ^j}\).
A bound at one matrix size gives no uniform bound at other sizes.
We first control products at a fixed evaluation. Localization will
then allow us to choose finitely many evaluations that together
detect the part of the orbit needed to return to word series.

\subsection{Columns of rational functions}\label{app:poles}

At a fixed evaluation, stacking matrix columns gives a recurrence
over \(K(s)\). Here we use only finite \(K\)-span on each family
\(c_{vw^j}\) for words \(v,w\). Products and sums introduce no poles
outside those of the initial column, letter matrices and error basis,
with infinity included in the list.
Over an algebraic closure \(k\) of \(K\) there are only finitely
many such poles. We take \(\pi=s-\alpha\) at a finite pole
\(\alpha\) and \(\pi=1/s\) at
infinity. Put \(F=k((\pi))\), \(O=k[[\pi]]\). In this subsection
valuation boundedness means
a uniform lower bound on entry valuations.

The \(O\)-span \(\Lambda\) of the columns \(c_v\) contains an
\(F\)-subspace \(L_0\) modulo which it is bounded. Here are details
of the completeness step. A bounded submodule is closed by elementary
divisor reduction over the discrete valuation ring, after scaling
it into \(O^m\). An unbounded submodule projects onto \(F\) in
some coordinate. If the kernel of that projection is unbounded,
induction on dimension supplies a line in the kernel. Otherwise let
\(x_n\) lift \(\pi^{-n}\). For \(n\ge j\) the difference
\(\pi^n x_n-\pi^j x_j\) lies in \(\pi^j\) times the bounded kernel.
The sequence is Cauchy. Its limit has coordinate one and lies in
every \(\pi^j\Lambda\) by closedness of that scaled kernel. Its whole
line therefore belongs to \(\Lambda\). In either case we continue in
the quotient by the line. Subspaces there lift inside \(\Lambda\)
because the line already lies in it. Any vector subspace contained in
\(\Lambda\) plus a bounded module maps to a bounded subspace modulo
\(L_0\), hence to zero. Since \(A_a\Lambda\) is contained in
\(\Lambda\) plus the bounded \(O\)-span of the error basis,
\(A_aL_0\subseteq L_0\).

We first exclude expanding eigenvalues on \(L_0\) one product at a
time. For a word \(w\) let \(M\) be its product in update order.
Over an algebraic closure we project to the generalized eigenspaces
of absolute value greater than one, using the standard
extension theorem for valuations. Comparing the least-valued terms
of a polynomial relation shows that nonzero algebraic elements have
rational valuation in units of the uniformizer. On the expanding space
the inverse powers tend to zero by Jordan form. Integer binomial coefficients
have norm at most one, also in positive characteristic. Denote the
restriction by \(J\), the projected column at \(vw^i\) by \(y_i\)
and the projected block error by \(e_i\). Then
\[
             y_0=J^{-n}y_n-\sum_{i=0}^{n-1}J^{-i-1}e_i .
\]
For each \(v\) the finite \(K\)-span hypothesis bounds \(y_n\),
since constants have norm at most one. This bound may depend on
\(v\), but the terminal term tends to zero. For fixed \(w\) the
block errors are combinations of fixed vectors with constant
coefficients, so the ultrametric inequality bounds the sum
independently of \(v\). The projection is thus bounded on
\(\Lambda\) and annihilates its whole \(F\)-subspace \(L_0\).
Every product on \(L_0\) has all eigenvalues of norm at most one.

To obtain a single bound for products of arbitrary length, we take
a common composition flag over the algebraic closure for the action
on \(L_0\). Each irreducible diagonal
block algebra is a full matrix algebra. One elementary proof first
notes that the commutant consists of scalars by the eigenspace
argument. Inductively, given independent vectors, after prescribing
the images of all but the last, the possible changes of the last
image form an invariant subspace. If zero, the last image is a
linear function of the preceding images whose component maps
commute with the algebra. Applying the identity contradicts the
independence. The initial step is irreducibility. This proves the
full matrix assertion. On each block we choose a basis of products.
Pairing an arbitrary product with those basis elements gives traces
of products, bounded by the eigenvalue estimate. The trace pairing
is nondegenerate even if the characteristic divides the block size,
since opposite matrix units pair to one and each unit detects an
individual entry. Inverting the fixed Gram matrix bounds all product
coordinates. In an off-diagonal path contribution only boundedly
many letters make strict changes of block, with diagonal products
between them. The ultrametric inequality bounds the sum independently
of the number of paths.

Projecting the recurrence onto \(L_0\) along a complement adds only
bounded errors, since the complementary components are bounded.
Iteration from \(c_e\) now gives boundedness everywhere. Powers of
the original denominators over \(K\) clear every finite pole at
once. The bound at infinity bounds the remaining polynomial degrees,
giving finite span over \(K\).

\subsection{Localization for a proper matrix polynomial}\label{app:local}

For a general word series, evaluation at \(sN\) has entries in
\(K[[s]]\subset K((s))\). It is the rationality hypothesis on
the updates, initial column and error basis that puts the orbit
in rational functions at each such evaluation. By
Section~\ref{app:poles} each evaluated orbit has finite \(K\)-span.
Let \(W\) be the original \(K\)-span in \(S^m\), and write
\(B(Q)\) for a polynomial in the updates in reverse word order.

Fix \(B=B(Q)\) with empty matrix value \(B(e)=0\). The free
polynomial \(Q\) itself may have a constant term. We claim that
\begin{equation}\label{eq:proper}
                        \dim_K B^m W<\infty .
\end{equation}
The errors \(c_{vQ}-B c_v\) have a finite
spanning list \(h_i\). Iterating at polynomial indices and using
a separate dependence among the \(c_{vQ^n}\) for each \(v\) gives
\[
       p_v(B)c_v\in\sum_i K[B] h_i,\qquad 0\ne p_v\in K[y].
\]
Let \(y\) act by \(B\). The \(K[y]\)-module \(B^m S^m\) is
torsion-free. Kernels of powers stabilize by \(m\) over a containing
division ring, and any polynomial factor with nonzero constant is
invertible by properness. A containing division ring is obtained
by sending the letter \(a\) to \(z_{a,0}T\) in skew Laurent series on independent
commuting position variables \(z_{a,i}\), \(i\in\mathbb Z\),
where \(Tz_{a,i}=z_{a,i+1}T\).
Leading-monomial inversion works by geometric expansion and different
words of a fixed length give different monomials. Explicitly, the coefficient of \(T^\ell\) for
\(a_1\cdots a_\ell\) is \(\prod_{i=1}^{\ell}z_{a_i,i-1}\).
The kernel of \(B^m\) in this division ring already contains every
vector killed by a power of \(B\), so \(B\) is injective on the
image of \(B^m\). Thus localization to \(K(y)\) preserves the
module. Multiplying the dependence by \(B^m\) and dividing by
\(p_v(y)\) shows that the localized span of \(B^mW\) is generated
by the \(B^mh_i\). At this point the dimension bound is over
\(K(y)\) only.

\subsection{Cyclic shifts in arbitrary characteristic}\label{app:cyclic}

We show that evaluations separate this finite-dimensional localized
span. They are \(K[y]\)-linear with \(y\) acting by the evaluated
\(B\), so they extend to the localizations. Clearing a common
polynomial denominator of a nonzero element gives
\(0\ne h\in B^m S^m\). Let \(d\) exceed the length of a nonzero
word coefficient in one component of \(h\).

With positions taken modulo \(d\), let \(F_d\) be the rational
function field in the periodic variables and \(\sigma\) the shift
by one. The skew Laurent series
\(F_d((T;\sigma))\) form a division ring. For multiplication use
\((uT^i)(vT^j)=u\sigma^i(v)T^{i+j}\). Every series with a nonzero
leading term factors as that monomial times \(1+L\) with \(L\) of
positive order, so the inverse exists by geometric expansion.
Substitution of \(z_{a,0}T\) for \(a\) preserves the chosen coefficient
as a distinct monomial because its positions do not repeat. The image
of \(h\) lies in the image of the \(m\)-th power of the substituted
matrix. Hence no further power of that matrix annihilates it.

For clarity, send \(u\in F_d\) to
\(\operatorname{diag}(u,\sigma u,\ldots,\sigma^{d-1}u)\)
and \(T\) to \(sC\), where \(C_{i,i+1\bmod d}=1\) and all other
entries vanish. Conjugation by \(C\) performs the shift. This faithful
matrix realization preserves the nonzero vector \(B^{md}h\). It
requires no roots of unity or division by \(d\), even when the
characteristic divides \(d\). Specialize the position variables to
constants of \(K\) keeping a nonzero coefficient of this vector,
which is possible since \(K\) is infinite. The letter matrices now
have the required form \(sN_a\). Their evaluated \(B\) acts on
columns of height \(md\) over \(K((s))\), so its power kernels
stabilize by \(md\). Factors with nonzero constant term in \(K[y]\)
act invertibly by properness. Thus the evaluated \(h\) survives
localization.

A finite subcollection of these evaluations suffices for injectivity
over \(K(y)\), since each additional evaluation can be chosen to
decrease the dimension of the remaining kernel. Each has
finite-dimensional image of \(B^m W\) over \(K\) even before
localization, by Section~\ref{app:poles}. As the original module was
torsion-free, this proves \eqref{eq:proper}.

\newpage
\subsection{The nilpotent kernel and the full orbit}\label{app:nilpotent}

Over the division ring with nonperiodic positions of
Section~\ref{app:local}, let \(L_1\) be a right subspace of minimum
dimension such that \(W\) has finite \(K\)-span modulo \(L_1\).
An intersection of two such subspaces still qualifies by mapping
\(W\) to the two quotients. Thus \(L_1\) is least. The inverse image
of \(L_1\) under a letter also qualifies by the recurrence with
finite-dimensional errors, so each letter preserves \(L_1\).
The kernel of any right-linear operator with finite-dimensional
\(K\)-image on \(W\) qualifies as well. Applying \eqref{eq:proper}
to each matrix \(B\) in the proper ideal of the generated unital
algebra now shows that \(B^m\) annihilates \(L_1\).

The Levitzki--Kolchin argument gives simultaneous nilpotence. In a
nonzero semigroup of nilpotents choose an operator \(U\) of least
positive rank. If \(U^2\ne0\), equality of ranks forces \(U\) to map
its image onto itself, contradicting nilpotence. Likewise \(UVU=0\)
for every member \(V\), since otherwise \(UV\) maps the image of
\(U\) onto itself. The span of this image and its translates is
nonzero, invariant and contained in the proper subspace \(\ker U\).
Induction on this span and its quotient gives a uniform nilpotence
index. Products long enough to kill the quotient send everything
into the span, where another bounded number of factors suffices.
The zero image needs no argument.

The original algebra modulo the kernel of empty evaluation is
finite dimensional. Its homomorphic image, the restricted algebra
on \(L_1\) modulo the image of that kernel, is therefore finite
dimensional too. This avoids requiring empty evaluation itself to
descend to the restriction. We lift a finite basis and include the
identity. Each letter and pair of lifts is a linear combination of
lifts plus one of finitely many ideal elements. Reducing adjacent
lifts shortens a product. If the image ideal has nilpotence index
\(b\), a product with \(b\) ideal factors vanishes even with lifts
between them, by two-sidedness. The remaining reduced products have
at most one lift between adjacent ideal factors and at each end.
Only finitely many remain, so the full image algebra is finite
dimensional. We project the recurrence onto \(L_1\) along a
complement. The
complementary parts and the resulting errors have finite \(K\)-span.
The image algebra acting on these errors and the initial component
gives finite \(K\)-span of all \(c_v\), proving the word-column
lemma.\hfill\(\square\)

\clearpage
\pdfbookmark[1]{References}{refs}


\begin{thebibliography}{99}
\setlength{\itemsep}{.28em}

\bibitem{balaji}
Nikhil Balaji, Lorenzo Clemente, Klara Nosan, Mahsa Shirmohammadi
and James Worrell.
\newblock \href{https://doi.org/10.1109/LICS56636.2023.10175707}{Multiplicity Problems on Algebraic Series and Context-Free Grammars}.
\newblock In \emph{38th Annual ACM/IEEE Symposium on Logic in Computer
Science (LICS 2023)}, 1--12, 2023.

\bibitem{clemente}
Lorenzo Clemente.
\newblock \href{https://doi.org/10.4230/LIPIcs.LICS.2026.29}{Commutative Algebras of Series}.
\newblock In \emph{41st Annual Symposium on Logic in Computer Science
(LICS 2026)}, LIPIcs \textbf{380} (2026), article 29, pp.~29:1--29:23.

\bibitem{forejt}
Vojt\v{e}ch Forejt, Petr Jan\v{c}ar, Stefan Kiefer and James Worrell.
\newblock \href{https://doi.org/10.1016/j.ic.2014.04.003}{Language equivalence of probabilistic pushdown automata}.
\newblock \emph{Information and Computation} \textbf{237} (2014), 1--11.

\bibitem{gs}
Seymour Ginsburg and Edwin H. Spanier.
\newblock \href{https://doi.org/10.1137/0304034}{Finite-Turn Pushdown Automata}.
\newblock \emph{SIAM Journal on Control} \textbf{4}(3) (1966), 429--453.

\bibitem{hk}
Tero Harju and Juhani Karhum\"aki.
\newblock \href{https://doi.org/10.1016/0304-3975(91)90356-7}{The equivalence problem of multitape finite automata}.
\newblock \emph{Theoretical Computer Science} \textbf{78}(2)
(1991), 347--355.

\bibitem{honkala97}
Juha Honkala.
\newblock \href{https://doi.org/10.1007/3-540-63246-8_17}{Decision problems concerning algebraic series with noncommuting variables}.
\newblock In \emph{Structures in Logic and Computer Science},
Lecture Notes in Computer Science \textbf{1261}, 281--290. Springer, 1997.

\bibitem{honkala}
Juha Honkala.
\newblock \href{https://doi.org/10.3233/FUN-2002-533-405}{A new class of algebraic series having a decidable equivalence problem}.
\newblock \emph{Fundamenta Informaticae} \textbf{53}(3--4) (2002), 315--320.

\bibitem{im}
Oscar H. Ibarra and Ian McQuillan.
\newblock \href{https://doi.org/10.1142/S0129054124430044}{Language Acceptors with a Pushdown: Characterizations and Complexity}.
\newblock \emph{International Journal of Foundations of Computer Science}
\textbf{36}(3) (2025), 345--370.

\bibitem{kuich}
Werner Kuich.
\newblock \href{https://doi.org/10.1007/3-540-58131-6_50}{On the multiplicity equivalence problem for context-free grammars}.
\newblock In \emph{Results and Trends in Theoretical Computer Science},
Lecture Notes in Computer Science \textbf{812}, 232--250.
Springer, 1994.

\bibitem{multicounter}
Qian Peng and Peiwei Wu.
\newblock Equivalence of Field-Weighted Reversal-Bounded Multi-Counter Automata.
\newblock Zenodo, 2026.
\href{https://doi.org/10.5281/zenodo.25851024}{doi:10.5281/zenodo.25851024}.

\bibitem{onecounter}
Qian Peng and Peiwei Wu.
\newblock Equivalence of Weighted One-Counter Automata.
\newblock Zenodo, 2026.
\href{https://doi.org/10.5281/zenodo.25850847}{doi:10.5281/zenodo.25850847}.

\bibitem{ss}
Arto Salomaa and Matti Soittola.
\newblock \href{https://doi.org/10.1007/978-1-4612-6264-0}{\emph{Automata-Theoretic Aspects of Formal Power Series}}.
\newblock Monographs in Computer Science. Springer, New York, 1978.

\bibitem{sen}
G\'eraud S\'enizergues.
\newblock \href{https://doi.org/10.1016/S0304-3975(00)00285-1}{\(L(A)=L(B)\)? decidability results from complete formal systems}.
\newblock \emph{Theoretical Computer Science} \textbf{251}(1--2)
(2001), 1--166.

\bibitem{sw}
Lance W. Small and Robert B. Warfield, Jr.
\newblock \href{https://doi.org/10.1016/0021-8693(84)90110-8}{Prime affine algebras of Gelfand--Kirillov dimension one}.
\newblock \emph{Journal of Algebra} \textbf{91}(2) (1984), 386--389.

\bibitem{cfg}
Spacedust9016.
\newblock \href{https://github.com/Spacedust9016/CFG1/blob/c5060ed7357eda61371710ffafb101ed766a65a8/docs/LINEAR.md}{Equivalence of unambiguous linear grammars}.
\newblock \emph{CFG1}, 29 December 2026.
\href{https://github.com/Spacedust9016/CFG1/blob/c5060ed7357eda61371710ffafb101ed766a65a8/lean/GeneralLinear.lean}{Formal statement at commit \texttt{c5060ed7357e}}.

\bibitem{valiant}
Leslie G. Valiant.
\newblock \href{https://doi.org/10.1016/S0019-9958(74)90839-0}{The equivalence problem for deterministic finite-turn pushdown automata}.
\newblock \emph{Information and Control} \textbf{25}(2)
(1974), 123--133.
\end{thebibliography}
\end{document}